\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.28in,textheight=9.04in,centering,headheight=14pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{fancyhdr}
\usepackage[hidelinks,bookmarksnumbered=true,unicode]{hyperref}
\hypersetup{pdftitle={Infinite Two-Generator Bounded Engel Groups of Prime Exponent and Torsion-Free Counterexamples},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Bounded Engel identities and local nilpotence, Kourovka Notebook Problem 14.70},
 pdfkeywords={Engel groups, small cancellation, prime exponent, local nilpotence}}
\setlist{leftmargin=1.85em,topsep=4pt,itemsep=3pt,parsep=2pt}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\textup{doi:\nolinkurl{#1}}}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}

\title{Infinite Two-Generator Bounded Engel Groups of Prime Exponent and Torsion-Free Counterexamples}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove that there is a positive integer \(k\) such that for every
sufficiently large prime \(p\) the relatively free two-generator
\(k\)-Engel group of exponent \(p\) has an infinite nonabelian simple quotient. The relatively
free group itself has infinitely many conjugacy classes of elements of
order \(p\). For the same \(k\) we construct two torsion-free two-generator
\(k\)-Engel groups which are not locally nilpotent. One is perfect and the
other has free abelianization of rank two. These examples answer
Plotkin's Question~14.70 in the \emph{Kourovka Notebook}.

The construction uses successive small cancellation quotients in which
certain pairs far along a commutator orbit generate finite nilpotent groups.
A uniform bound on successive reversals of translation axes allows us to
keep the Engel index fixed. In an auxiliary quotient two relations
independent of \(p\) kill the abelianization and persist in a torsion-free
reduced product. We use Coulon's geometric results of 2014 and 2016.
Appendix~A gives explicit bounds.
\end{abstract}

\section{Statement and strategy}

We use the commutator convention
\[
 [u,v]=u^{-1}v^{-1}uv,\qquad e_0(u,v)=u,\qquad
 e_{i+1}(u,v)=[e_i(u,v),v].
\]
A group is \emph{\(k\)-Engel} if \(e_k=1\) on all pairs and
\emph{locally nilpotent} if each finitely generated subgroup is nilpotent.
Let \(F(z_1,z_2)\) be free on \(z_1,z_2\). For a positive integer \(k\) and a prime \(p\), put
\[
 B(k,p)=\big\langle z_1,z_2\;\big|\;w^p,\ e_k(w,v)
    \quad (w,v\in F(z_1,z_2))\big\rangle,
\]
where \(w,v\) range over all words in the generators and their inverses.

\begin{theorem}\label{thm:main}
There is a positive integer \(k\) such that for every sufficiently large prime \(p\)
the group \(B(k,p)\) is infinite of exponent \(p\). It has infinitely many conjugacy
classes of elements of order \(p\) and an infinite nonabelian simple
quotient generated by the images of \(z_1,z_2\).
\end{theorem}

\begin{corollary}\label{cor:torsionfree}
For the same \(k\) there is a torsion-free two-generator \(k\)-Engel
group that is not locally nilpotent. Such a group can be chosen perfect.
\end{corollary}

The proof of Corollary~\ref{cor:torsionfree} uses the uniformity in the
prime. We form the product over the primes in the theorem and divide
out the sequences of finite support. The subgroup generated by the two
sequences of marked generators satisfies the common law (Section~11.2). This subgroup is torsion-free since only finitely many
primes divide any given positive integer. To obtain a perfect example we
use quotients in which the generators satisfy the same two relations for
every prime. Perfectness alone need not pass to a subgroup.

B.~I.~Plotkin's Problem~14.70 in the \emph{Kourovka Notebook} \cite{plotkin}
asks whether a finitely generated \(n\)-Engel group can fail to be nilpotent.
Each \(B(k,p)\) in Theorem~\ref{thm:main} gives an affirmative answer.
A finitely generated nilpotent torsion group is finite because its lower central
factors are finitely generated abelian torsion groups. Thus bounded Engel groups
need not be locally nilpotent. Two generators are minimal since cyclic groups are abelian.

Rips and Juh\'asz announced that free \(n\)-Engel groups of rank at
least two are not locally nilpotent for \(n\ge20\) \cite{rips18}.
That announcement does not address infinitude after imposing
the additional law \(w^p=1\). Theorem~\ref{thm:main} establishes it
for every sufficiently large prime at a single, much larger index.

The simple quotient answers Question~2 of Bajorska and Macedo\'nska
\cite{bm} and is also a quotient of the finite residual of \(B(k,p)\)
(Section~11.1). The conjugacy assertion concerns \(B(k,p)\) itself.
Every finitely presented group mapping onto \(B(k,p)\) or either
torsion-free example contains a nonabelian free subgroup (Section~11.3).
We do not determine the least Engel index for which local nilpotence can fail.

\paragraph{Effectiveness.}
Both results hold with \(k=n_\star=2^{10^{36}}\). Theorem~\ref{thm:main}
then applies to every prime \(p>2^{n_\star}\). The least such prime gives
an individual counterexample. In fact Section~2 fixes integers \(n<n_\star\)
and \(P<2^n\) before the first quotient. All conclusions hold for
every \(k\ge n\) and, in the prime-exponent case, every prime \(p>P\).
Indeed \(e_n=1\) implies \(e_k=1\), giving a natural surjection
\(B(k,p)\to B(n,p)\).
The qualitative argument needs no numerical bounds on the constants in Coulon's
geometric small cancellation theorem. Appendix~A supplies them for Section~2.3.

\subsection{Filling subgroups along a commutator orbit}

For a pair of group elements we define
\[
 W_0(a,b) = b,\qquad W_{i+1}(a,b) = W_i(a,b) a W_i(a,b)^{-1}.
\]
We use ordinary products, with the rightmost map acting first for a left action. Subscripts on
\(W\) count iterations, so that \(W_{i+j}(a,b) = W_j(a,W_i(a,b))\). These words give the exact
identity
\[
 e_i(x,y) = y^{-i} W_i(y,yx^{-1})^{-1} y^{i+1}.
\]
Indeed at \(i = 0\) the right side is \(x\). Substitution in \(e_i^{-1} y^{-1} e_i y\)
replaces the middle \(W_i^{-1}\) by \(W_i y^{-1} W_i^{-1}\), with outer powers \(y^{-i-1}\)
and \(y^{i+2}\). We seek \(W_n(a,b) = a\) for every \(a,b\). In a group of nilpotency class at
most \(c\) we have \(W_c(a,b) = a\). Indeed \(W_i a^{-1}\) belongs to the \((i+1)\)-st lower
central subgroup, since the next error is \((W_i a^{-1})a(W_i a^{-1})^{-1}a^{-1}\).

If we made every pair generate a finite subgroup, the group on our two
generators would itself be finite. The point is to impose finiteness
farther along the orbit. Let \(a\) be elliptic and \(h\) a conjugate
of \(a\). When their almost fixed sets are far apart, the bridge between
them doubles under \(h \mapsto hah^{-1}\). After \(m\) doublings we
impose a finite nilpotent quotient on the subgroup generated by \(a\)
and \(W_m(a,h)\) together with a finite kernel. Two features of the
resulting long edge allow us to satisfy small cancellation simultaneously
for the conjugates of these subgroups.

\begin{itemize}
\item Along the edge, successive turns determine partial conjugations
in a finite subgroup. By distinguishing four classes of positions we
retain the requisite injectivity when passing to an earlier stage.
The stabilizer detected in this way becomes constant after a bounded
number of doublings.

\item The odd part of the position of a turn determines its sign.
A long overlap forces the two grids of turns to align, whence one of
the two candidate subgroups contains the other. It therefore suffices
to fill the maximal candidates.
\end{itemize}

At the same time we kill the \(p\)-th powers of short translations.
These relations ensure torsion in the limit and control the width of
the corresponding axes. The relations on pairs yield the Engel
identity, but there is a difficulty in passing from one quotient to the
next. A short pair may lift to translations in the preceding space.
Even when their translation lengths agree, the axes may nearly reverse
direction at successive iterations. A product identity for the associated
rotations, together with a calculation in a class-two quotient of a
finite subgroup, rules out eight aligned reversals. This bound allows us to use the same Engel index
at every stage.

\subsection{Relation to earlier approaches}

A bound shared by all pairs is essential. Golod's nil-algebra construction
\cite{golod} gives infinite finitely generated torsion groups. In his later
examples \cite{golod66}, all two-generator subgroups of an infinite
three-generator \(p\)-group are finite. Each pair therefore satisfies an
Engel identity, but its index may depend on the pair. For odd primes
Petschick \cite[Theorem~1.1]{petschick} embeds an Engel branch
\(p\)-group in a two-generator non-nilpotent Engel group. A common law
would force the finitely generated, residually finite branch subgroup
to be nilpotent by Wilson's theorem below. The Burnside
constructions of Adian and Ol'shanskii \cite{adian,olshanskii} show how
infinitude can coexist with a fixed exponent. Imposing an Engel law as well
requires control of the orbit of \emph{every} pair. For small index this can
force local nilpotence. Havas and Vaughan-Lee \cite[Theorem~1]{havas} prove
that every \(4\)-Engel group is locally nilpotent.

There is a second restriction. Wilson \cite{wilson} proves that a
residually finite \(n\)-Engel group is locally nilpotent. See also
Traustason \cite[Theorem~3.2]{traustason} for the finitely generated,
residually nilpotent formulation. In the bounded-exponent setting,
Zelmanov's solution of the restricted Burnside problem
\cite{zelodd,zeltwo} already bounds the orders of finite quotients
in terms of the exponent and the number of generators. Consequently,
finite quotients cannot witness the infinitude we seek. The infinite
quotients in this proof have a geometric action at each finite stage.
We deduce the common Engel identity in the direct limit.

In 2012 Plotkin \cite[p.~F]{plotkin12} reported that a solution for
sufficiently large \(n\) followed from a course of lectures by E.~Rips
and that Rips and A.~Juh\'asz were preparing an account.
The comment on Problem~14.70 \cite{plotkin} also mentions Rips's lectures.
In 2014 Navas \cite[p.~865]{navas} discussed whether every finitely
generated torsion-free \(n\)-Engel group is locally nilpotent. He
reported that Juh\'asz and Rips had announced a negative answer for
large \(n\). With the convention \(D_0=f\),
\(D_{i+1}=D_i gD_i^{-1}g^{-1}\), one has \(D_i=W_i(g,f)g^{-1}\)
for \(i\ge1\), so the two conventions give the same law.

Rips's 2014 lecture \cite{rips} described a generalized small cancellation
approach. His 2018 Amitsur Symposium abstract \cite{rips18}, on joint work
with Juh\'asz, explicitly announced that for every \(n\ge20\) the free
\(n\)-Engel group of rank at least two is not locally nilpotent.
In 2025 Atkarskaya \cite{atkarskaya} described continuing work on the
large-index problem. These accounts do not give a complete written proof
of the announced result.

We use Coulon's cone theorem \cite{c14} to impose the two laws together.
The fillings now include subgroups with finite noncyclic images, and we
must control the two-variable word uniformly under these fillings. The
uniformity in \(p\) then yields the torsion-free examples by the reduced
product construction of Section~11.2.

For the idea of remembering the action of a normalizer on a finite
subgroup, compare Coulon \cite[Proposition~4.40 and Remark~4.41]{even}.
The lifting of conjugations between old subgroups of the pair quotients
is proved in Sections~3.3 and~6.1. Section~3.1 discusses an earlier
proposal for the finite-group construction. The proof is independent of
the unrefereed work of 2025 and 2026 cited here.

\subsection{Organization}

The proof separates the construction of the sequence of quotients from
the proof of the Engel identity. Sections~3--4 deal with finite subgroups
and partial conjugations. Sections~5--6 give the metric estimates for
passage to a quotient, and Sections~7--8 construct the family of subgroups
to which we apply them.

More precisely, at stage \(i\) we know the history of the finite subgroups
and the bounds \eqref{eq:10}--\eqref{eq:14}. These imply the algebraic
assertions of Section~4 and the variable-distance estimate of Section~5.3.
With this information alone, Sections~7--8 verify the three hypotheses
at the beginning of Section~6 for each ordinary nonempty filling.
Section~6 then gives the induction hypotheses at stage \(i+1\).
Section~\ref{sec:perfect} treats the first step separately.

Once the sequence is constructed, Sections~9--10 bound the number of
iterations in the translation case. Section~11 deduces the common law
for short pairs and passes to the limit. Appendix~A supplies the numerical
constants. The proof is independent of the companion checks.

\section{Geometric input and parameters}

For an axial filling the kernel is cyclic. For a pair filling it need
not be cyclic, so we require the geometric small cancellation theorem
for a \emph{general family}.

\subsection{The cone quotient}

We use Coulon \cite{c14}, with numbering as in the author's text
\arxiv{1302.6933v2}. The general theorem in Section~6.1 of that paper
(Theorem~6.11) has no torsion-free hypothesis. Such a hypothesis occurs
in the application to Burnside groups. For the geometry of the pieces
and the quotient we also use Lemma~2.21, Corollaries~3.12--3.13,
Propositions~3.14--3.15, Lemmas~5.7--5.8 and Proposition~6.7.

Write \((x\mid y)_o = (d(o,x)+d(o,y)-d(x,y))/2\). Our convention for hyperbolicity is \((x\mid
y)_o \ge \min ((x\mid z)_o,(y\mid z)_o)-\delta\). A set \(C\) is \(\alpha\)-quasiconvex if
\(d(o,C) \le (x\mid y)_o + \alpha\) for all \(x,y\) in \(C\) and all \(o\) in the space.
Strong quasiconvexity means \(2\delta\)-quasiconvexity together with intrinsic path distances
at most ambient distances plus \(8\delta\).

In the cone-off each filling kernel acts by rotations about the apex
of its cone. Away from the apices the projection to the quotient is
locally isometric. We shall need a quantitative form of this fact to
lift short displacements. The theorem distinguishes the bounds on
hyperbolicity and overlap in the base, the minimum cone radius and the
hyperbolicity constant
\(D\) of the quotient. To obtain explicit bounds, including \(D=10^8\),
we replace the appeal to Proposition~5.27 in the proof of Proposition~6.4
by a finite comparison and then apply the rotation family theorem directly
(Appendix~A).

\begin{theorem}[Cone quotient, after Coulon]\label{thm:cone}
Let \(G\) act properly and cocompactly by isometries on a proper geodesic
\(\delta\)-hyperbolic space \(Z\). Let \((N,Y)\) run over a \(G\)-invariant family of pairs
with finitely many orbits, \(Y\) nonempty, closed and strongly quasiconvex, \(N\) a normal
subgroup of \(\Stab (Y)\) acting cocompactly on \(Y\) for the intrinsic path metric. Suppose
\[
 \begin{gathered}
 0<\delta\le 10^{-1000},\qquad \rho\ge 10^{35},\\
 \diam(N_{5\delta}(Y)\cap N_{5\delta}(Y'))\le 10^{-1000}
     \quad\text{for distinct pairs},\\
 \inf_{z\in Z}d(z,gz)\ge 10\pi\sinh\rho
     \quad\text{for every }1\ne g\in N\text{ and every }(N,Y).
\end{gathered}
\]
Here \(N_r\) means a closed \(r\)-neighborhood and the distance \(d_Y\) on a piece \(Y\) is
its intrinsic path distance. Attach hyperbolic cones of radius \(\rho\) over the \(Y\),
obtaining \(\dot Z\). Divide by the normal subgroup \(J\) generated by all \(N\), obtaining
\(X' = \dot Z/J\), with \(G' = G/J\). Then the following conclusions hold.

\begin{enumerate}
\item The space \(X'\) is proper, geodesic and \(D\)-hyperbolic. The action of \(G'\) is
proper and cocompact. The map \(Z \to X'\) is equivariant for the quotient map and
\(1\)-Lipschitz.

\item Apices in either space \(\dot Z\) or \(X'\) have pairwise distance at least \(2\rho\).
The stabilizer at the apex over \(Y\) in \(X'\) is \(\Stab (Y)/N\). The projection is a
covering off the apices. If \(z\) in \(\dot Z\) has distance \(t\) from the apices, every
nontrivial \(j\) in \(J\) satisfies \(d(z,jz) \ge \min (2t,\rho /5)\). For \(r \le \rho /20\)
and \(t \ge 2r\) the projection maps the ball of radius \(r\) isometrically onto the ball of
radius \(r\) below, including the boundary.

\item Within distance \(<\rho\) of a specified apex upstairs one is in its cone. In this cone,
the coordinate \(r\) in \((y,r)\) is the distance from the apex. Radial projection from
\((y,r)\) to \(y\) costs \(\rho -r\). The cone formula at unequal radii is given in
Appendix~A. Two points of the same radius \(r\) have cone distance \(d_c\) given by
\[
 \sinh\frac{d_c}{2}=\sinh r\,\sin\!\left(\frac12
    \min\!\left\{\pi,\frac{d_Y(y,y')}{\sinh\rho}\right\}\right).
\]
If the distance in \(\dot Z\) is \(<\rho -r\) it agrees with the cone distance. For \(z,z'\)
in \(Z\) at distance \(u < 2\rho\) in \(\dot Z\) one has \(d_Z(z,z') \le \pi \sinh (u/2)\).
This last inequality follows from Coulon's lower comparison by the cone function for distances
in the base. The metric below is the quotient metric.
\end{enumerate}
\end{theorem}

Before rescaling, the same hyperbolicity bound \(D\) applies at every stage.
In these proper geodesic spaces any two distinct ideal points are joined by
a line. By a geometric action we mean a proper cocompact isometric action.
For such actions on proper geodesic hyperbolic spaces we use the elementary
structure theorem of \cite[Section~2.6]{c14}. The infinite-order elements
are loxodromic. The stabilizer of the unordered pair of endpoints of a loxodromic \(g\) is its
maximal elementary subgroup \(E(g)\), and two loxodromics sharing an endpoint have the same
unordered endpoints.

These facts also follow from Coulon \cite{c16}, Propositions~3.21
and~3.27 and Corollary~3.28 (in print, Propositions~3.22 and~3.29
and Corollary~3.30). Throughout, we give the numbering of the author's
text \arxiv{1311.0855v1} for this paper, with the journal numbering
in parentheses.

Once all torsion is known to have odd order, an elementary subgroup is finite or
finite-by-infinite-cyclic, since a lift of a reflection of the infinite dihedral quotient
would have even finite order. In particular all the torsion in an elementary subgroup forms a
finite normal subgroup. We use ``elementary'' and ``virtually cyclic'' interchangeably in this
setting.

\subsection{A choice of constants}

We fix the constants in the order in which they occur below. The bounds
leave considerable latitude, but it is important that the Engel index be
fixed before the prime. The function \(C(u)\) is needed only at positive
integers.
\[
 \begin{aligned}
 D&=10^8,  & C(u)&=2^{100000u},\\
 b_0&=10^7D, & C_0&=C(b_0),\\
 W&=10^5b_0, & s&=10^7W,\\
 T&=10^4s, & b_1&=100s,\\
 C_1&=C(b_1), &\rho&=10^6 b_1,\\
 \eta&=10^{-1010},& F_\rho&=\lceil\sinh\rho\rceil,\\
 c&=10^8 F_\rho/\eta, &m&=3c+12,\\
 A&=10^6(c+10)C_0, & V&=A+\rho+T+c+1/\eta.
\end{aligned}
\]
\[
\begin{aligned}
 L&=10^{120}\cdot 2^{2m} V^2,\\
 \varepsilon&=\eta/L,\qquad j_0=\varepsilon/C_0,\qquad U_0=C_1/\varepsilon,\\
 P&=10^6 C_0 F_\rho/\varepsilon^2+c,\\
 B(d)&=A+100(c+12)(d+b_0),\\
 R_0&=c C_0,\qquad n=4R_0+m+c+2.
\end{aligned}
\]
All the parameters used as counts are integers. We now fix a prime
\(p>P\). In the construction we work with finite groups of exponent
dividing \(p\) and class at most \(c\), where \(c<p\). The letter \(W\) denotes
the width bound, whereas \(W_i\) denotes a word. We measure \(L\)
\emph{before} rescaling, so that an edge of nominal length \(L\) has
length \(\eta\) after rescaling. At each step we recover the same lower
bound \(j_0\) on stable lengths.

The order of these choices has a geometric meaning. Although \(\rho\)
is much larger than \(T\), we choose \(c\) after \(\rho\), so that
\(\eta c\) already exceeds \(1000 \sinh \rho\). The factor \(2^{2m}\)
in \(L\) makes each short edge longer than the sum of the errors along
a whole long edge. With \(p\) chosen after \(L\), even a translation
of length \(j_0\) rescaled by \(\varepsilon\) has a \(p\)-th power long
enough for the cone theorem. Indeed \(p > c\), \(\varepsilon p j_0 > 10\pi \sinh \rho\),
\(2000\eta < 10^{-1000}\) and \(\varepsilon D <
10^{-1000}\).
For reference, these choices give
\[
 \begin{aligned}
 b_0&=10^{15}, &W&=10^{20}, &s&=10^{27}, &T&=10^{31},\\
 b_1&=10^{29}, &\rho&=10^{35}, &C_0&=2^{10^{20}}, & C_1&=2^{10^{34}}.
\end{aligned}
\]
Thus \(C_1 < 2^{\rho} < \sinh \rho \le F_\rho < 2^{3\rho/2}\). The constants \(C_0\) and \(C_1\) bound
distances in the rescaled base obtained from short movements in the cone space. For the width
\(W\) we use a more precise comparison along a geodesic of the base, given in Section~6.2.
This is why \(W\) can be much smaller than \(C_0\).

\subsection{Comparison with the stated index}

Here \(c=10^{1018}F_\rho\). Since \(e^2<8\), even rounding up
\(\sinh\rho\) leaves \(F_\rho<2^{3\rho/2}\). Using \(10^{1018}<2^{4072}\)
and \(m=3c+12\) gives
\[
  n < 8cC_0 < 2^{3\rho/2+10^{20}+4075} < 2^{10^{36}}=n_\star.
\]
Also \(A<c^3\) and \(V<2c^3\). Since \(2m=6c+24\) and
\(2^{24}\cdot 4\cdot 10^{120} c^6<2^c\) for \(c\ge10^6\), we have
\[
 \begin{gathered}
 L<2^{7c},\qquad 1/\varepsilon<2^{8c},\qquad U_0<2^{9c},\\
 P<2^{20c}<2^n.
 \end{gathered}
\]
The last bounds follow from \(C_0,C_1,F_\rho,1/\eta,10^6<c<2^c\)
and \(20c<4cC_0\).

Only the explicit comparison with \(n_{\star}\) uses numerical constants for the cone theorem.
For the qualitative assertion we may choose an integer \(D\ge10^8\) bounding the output,
then an integer \(\rho\ge10^6 b_1\) above the required radius, and finally
an integer \(1/\eta\ge10^{1010}\) so large that \(\eta D\) and \(2000\eta\)
meet the two input thresholds. All other defining formulas remain unchanged, including
those for \(F_\rho\) and \(V\). The estimates \(m \le 4c\), \(A < c^3\)
and \(U_0 < 2^{9c}\) still hold since \(c\) dominates \(\rho,C_1,1/\eta\). We work with \(n\) and any prime \(p > P\) in the proof.

\section{The finite subgroups used at a step}

\begin{definition}
Conjugation in exponents is on the right, \(t^g = g^{-1}tg\). Denote by \(\mathcal V\) the
class of finite groups of class \(\le c\) and exponent dividing \(p\). It is closed under
subgroups, quotients and finite direct products.
\end{definition}

\subsection{A two-generator group \texorpdfstring{\(U\)}{U}}

\begin{definition}
Over the field with \(p\) elements take the algebra of noncommuting polynomials in \(X,Y\)
with all monomials of degree \(>c\) set to zero. Let \(I\) be its augmentation ideal. In
\(1+I\) put
\[
 x = 1+X,\qquad y = 1+Y,\qquad U = \langle x,y\rangle.
\]
The filtration by \(1+I^j\) is central, since every element of \(1+I^j\) commutes with \(1+I\)
modulo \(1+I^{j+1}\). The \(p\)-th power of \(1+f\) is \(1+f^p = 1\). Thus \(U\) belongs to
\(\mathcal V\). Its degree-one coordinates give the independent abelian images of \(x,y\) and
a map \(U \to C_p\) taking both to the same generator. Use \(C_p\) for a cyclic group of order
\(p\). Call conjugates of \(\langle x\rangle\) and \(\langle y\rangle\) the coordinate
subgroups.
\end{definition}

\begin{lemma}[Centralizers and cyclic coefficients]\label{lem:ports}
Set \(Z_0=U\cap(1+I^c)\). The centralizer of a nonidentity element of
\(\langle x\rangle\) is \(\langle x\rangle Z_0\), and the analogous
formula holds for \(y\). Each coordinate subgroup is centralized by its
normalizer. Under the map \(C_p\ast C_p\to U\) given by \(x,y\),
every cyclically reduced alternating word of syllable length between
\(2\) and \(c\) avoids all coordinate subgroups.
\end{lemma}
\begin{proof}
We use the homogeneous components to compute the centralizers and a
conjugacy invariant to distinguish the alternating words.

\begin{enumerate}
\item The subgroup \(Z_0\) is central, and \(\langle x\rangle Z_0\) denotes the product of the
two subgroups. Every nontrivial power of \(x\) generates \(\langle x\rangle\), so it suffices
to compute the centralizer of \(x\). A homogeneous polynomial of degree \(j<c\) commuting with
\(X\) is a multiple of \(X^j\). Comparing the first letters in \(fX=Xf\) shows that \(f\)
begins with \(X\), and removing this letter gives the induction. Setting \(Y=0\)
on a member of \(U\) gives a power of \(x\). After dividing a member of the
centralizer of \(x\) by this power, no nonconstant pure \(X\) term remains.
Hence all components of degrees \(1\) through \(c-1\) vanish.
Interchanging the variables gives the assertion for \(y\). Also the normalizer of a coordinate
subgroup centralizes it, by the degree-one coordinates.

\item Let \(k\) be the syllable length of the word in the statement. Cyclic reduction implies
that \(k\) is even. In degree \(k\) we sum the coefficients of the two alternating monomials
\(XYXY\ldots\) and \(YXYX\ldots\). This linear functional on the algebra takes the same value
on \(fg\) and \(gf\), by cyclically rotating the concatenation of two monomials. It is
therefore invariant under conjugation by units, since applying it to \((u^{-1}f)u\) gives its
value on \(f\).

It vanishes on powers of \(x\) or \(y\). On the word in question it is the product of the
nonzero syllable exponents. Indeed each syllable must contribute exactly one letter to an
alternating monomial of length \(k\). This proves the assertion, including separation from the
identity.
\end{enumerate}
\end{proof}

The ordinary short-word test using alternating monomials and the idea of
replacing a free product by a finite nilpotent group also occur in the
unpublished proposal \cite{sauers}. The cyclic test above
gives the separation from conjugates of subgroups that we need.

\subsection{Finite subgroups under successive quotients}

Let us consider a finite sequence of epimorphisms starting at a free group.
We assume the following properties for the steps already taken.
Section~6 shows how they pass to the next quotient.

\begin{itemize}
\item Every finite subgroup belongs to \(\mathcal V\). Every earlier finite subgroup embeds under projection.

\item In a step \(G \to G'\), call a finite subgroup old if it is conjugate to the image of a
finite subgroup of \(G\). Conjugations between old finite subgroups lift \emph{as maps}.
Explicitly, given finite subgroups \(F_1,F_2\) of \(G\) and an element of \(G'\) conjugating
the image of \(F_1\) into the image of \(F_2\), the resulting map \(F_1 \to F_2\) is induced
by conjugation by a single element of \(G\). The element upstairs need not project to the
specified conjugator.

\item Every finite subgroup which is not old, called new, belongs to a unique apex stabilizer
\(Q\). An element conjugating a new subgroup of \(Q\) into \(Q\) belongs to \(Q\). The
stabilizers and their old subgroups have the descriptions below, equivariantly under
conjugacy. In this history we record only apices with nontrivial
stabilizer, regarded as a \(G'\)-set.
\end{itemize}

For an \emph{axial} stabilizer \(Q = K \rtimes C_p\), the old subgroups are precisely the
subgroups of \(K\). For a \emph{pair} stabilizer \(Q = K \rtimes U\) the elements \(x,y\) act
identically on \(K\), via the indicated map onto \(C_p\). The old subgroups are precisely the
subgroups of conjugates in \(Q\) of
\[
 K\langle x\rangle,\qquad K\langle y\rangle.
\]
We call these two subgroups and their \(Q\)-conjugates the ports. Each
displayed subgroup is the marked image of an old finite subgroup. Some
conjugation in \(G'\) carries \(y\) to \(x\) and fixes \(K\) pointwise.

Consequently the homomorphism
\[
 r\colon Q\longrightarrow K\langle x\rangle,\qquad
 r|_K=\mathrm{id}_K,\qquad r(x)=r(y)=x
\]
on a pair stabilizer agrees on \emph{each entire port} with a conjugation in
\(G'\). Indeed, for a conjugated port we first conjugate back, apply the
given switch if necessary and then conjugate by the \(r\)-image of the
original conjugator in the appropriate direction. In particular \(r\)
is injective on each port.

\begin{lemma}[Realizing normalizer actions]
For any finite subgroup \(F\) in the current group there is one member \(P_F\) of \(\mathcal
V\) containing \(F\) in which all automorphisms of \(F\) induced by its current normalizer can
be realized by conjugations.
\end{lemma}
\begin{proof}
The required finite group comes from the first occurrence of \(F\).
As long as the subgroup is old we lift it with its markings. By the
second induction hypothesis every induced map lifts with it. At the
first stage where the lifted copy is new its whole normalizer lies in
its finite apex stabilizer. We may therefore take for \(P_F\) the image
of this stabilizer, undoing the identifying conjugations so that it
contains \(F\) itself. The same earlier copies of \(F\) serve for all
the maps, since the lifting assertion holds for any fixed choice of
marked finite groups. If we reach the free group then \(F\) is trivial.
We need neither a homomorphic choice of conjugators nor a simultaneous
retraction of the different normalizers.
\end{proof}

\subsection{The two types of apex stabilizer}

The following example explains the compatibility condition on the actions
on \(K\). Let \(K\) be elementary abelian of rank two with basis \(e,f\).
Consider the two automorphisms
\[
 e\mapsto e+f,\quad f\mapsto f
 \qquad\text{and}\qquad e\mapsto e,\quad f\mapsto e+f.
\]
Each separately gives a semidirect product with \(C_p\) of class two and exponent \(p\).
Indeed its difference from the identity has square zero, so the commutators with \(K\) are
central and the sum of the first \(p\) powers of the automorphism is zero in odd
characteristic. Yet the two groups cannot be embedded over this \(K\) in a finite \(p\)-group.
Their actions would generate a \(p\)-subgroup of the automorphism group of \(K\). The product
of the two matrices has trace \(3\), whereas every matrix of \(p\)-power order in dimension
two in characteristic \(p\) is unipotent and has trace \(2\).

These actions are finite-field analogues of the crossed actions in the proof of
Fitzpatrick and Wiegold \cite[Theorem~1]{fitzpatrick}. See also the crossed
pair in \cite{sauers}. The reflected path will give identical actions on
\(K\), which also allows the retraction of Section~3.2.

We describe the subgroups \(E\) to which the two types of quotient will be applied. Each \(E\)
will be the full stabilizer of the corresponding geometric piece.

\begin{itemize}
\item For a maximal infinite elementary group \(E\) with finite kernel \(K\), write \(E = K
\rtimes \langle t\rangle\) with \(t\) projecting to a generator of the infinite cyclic
quotient. Its action on \(K\) is induced by some element of \(P_K\). Thus \(t^p\) centralizes
\(K\), and \(E/\langle t^p\rangle = K \rtimes C_p\) belongs to \(\mathcal V\).
Indeed the map into \(P_K \times C_p\) which is the identity on \(K\) and
sends \(t\) to the pair consisting of the inducing element and the cyclic
generator embeds the displayed quotient. The same argument with the
infinite cyclic factor embeds \(E\) in \(P_K \times \Z\). In particular every elementary
subgroup is nilpotent of class at most \(c\). In the axial filling the designated old subgroup
is \(K\).

\item For a pair filling we will have \(E = K \rtimes \langle a,y_0\rangle\) where \(\langle
a,y_0\rangle\) is \(C_p \ast C_p\) on the indicated factors, \(K\) is finite, and the two
factors act identically on \(K\). Moreover \(y_0 = w a w^{-1}\) where \(w\) normalizes \(K\)
and acts as \(a\) on it. The map from \(E\) onto \(K \rtimes U\) which
fixes \(K\) and sends \(a,y_0\) to \(x,y\) is thus well defined. The
quotient embeds in \(K\langle
a\rangle \times U\) by means of the action
map \(U \to C_p\) in the first component. Here
\(K\langle a\rangle\) is finite and is in \(\mathcal V\) by induction. The element \(w
a^{-1}\) centralizes \(K\) and carries \(a\) to \(y_0\) by left conjugation, so its inverse
supplies the required switch after projection.
\end{itemize}

For either filling we write \(N\) for the kernel and \(Q\) for the quotient. The finite subgroups
of \(E\) in the pair case lie in conjugates of \(K\langle a\rangle\) or \(K\langle
y_0\rangle\). Indeed a finite group acting on the tree of the free product fixes a vertex, by
taking the center of a finite invariant subtree and using that the action has no edge
inversions. In the axial case they lie in \(K\). They all embed in \(Q\).

\begin{lemma}[Local transport]
Two finite subgroups in \(E\) that project to the same subgroup of \(Q\) are conjugate in
\(E\) \emph{by a conjugation realizing the identification of each element by its image}. More
generally one can lift the marked maps between them induced by \(Q\).
\end{lemma}
\begin{proof}
It suffices to treat identical images, since any given conjugator in
\(Q\) lifts to \(E\). If the common image lies in \(K\), both original
subgroups already lie there by the description of finite subgroups
and injectivity on the finite cyclic factors. The marked identification
is then the identity.

Otherwise we conjugate both subgroups into standard ports in \(E\).
For the resulting transport between standard ports in \(Q\), the
subgroups have nontrivial projection to \(U\). The degree-one coordinates
therefore force the same factor type on both sides. The \(U\)-component
of the conjugator centralizes the corresponding coordinate subgroup, so it
lies in that factor times \(Z_0\). The central part acts trivially on \(K\)
since its degree-one coordinates vanish. Thus the entire marked transport
is induced within the corresponding standard port, which embeds from
\(E\). Undoing the two initial conjugations proves the assertion
independently of any lifting property for \(G \to
G'\).
\end{proof}

\section{Two tests for partial conjugations}

The assertions of Section~3.2 are assumed up to the group \(G\) under discussion. A table for
a letter \(d\) consists of finitely many pairs \(u,v\) with \(u^d=v\). Its sources generate a
subgroup on which the whole map is specified. We keep the order and repetitions of the
individual entries in every table. A transition traversed backwards is recorded in the forward
table with its ends exchanged.

The following observation allows us to pass to earlier quotients.
Suppose the subgroup \(H\) generated by all the entries is finite, and
regard these entries as markings. As long as the subgroup is old, a
single conjugation puts it in the image of an earlier finite group.
We lift the subgroup with its markings. The marked conjugation property
lifts each whole table, separately for each letter. At the first stage
where \(H\) is new, it lies in a unique apex stabilizer \(Q\). A table
is \emph{internal} if a single element of \(Q\) realizes it, and
\emph{external} otherwise. For an external table in \(Q\), both the
source and the target subgroup must be old, since otherwise uniqueness
for new subgroups would force the conjugator to lie in \(Q\). If we
reach the free group, \(H\) is trivial.

\subsection{One letter}

\begin{lemma}[One letter]
Suppose the \(c+2\) elements \(g_i = g^{h^i}\), \(0 \le i \le c+1\), generate a finite
subgroup. Then the subgroup is normalized by \(h\).
\end{lemma}
\begin{proof}
It suffices to preserve two overlapping windows of conjugates.
We first map the marked subgroup to a member of \(\mathcal V\) in
which a single internal conjugation induces the given table. The map
will be injective on each of the two subgroups generated by the windows
of indices \(0,\ldots,c\) and \(1,\ldots,c+1\).

We lift the table as above. An internal table already gives the desired
map. Otherwise both windows are old. The stabilizer cannot be axial,
since the windows together generate the new subgroup \(H\). In the pair
case the retraction \(r\) acts by conjugation on each window. Composing
these two conjugations with the original one gives a single conjugation
in the ambient group inducing the resulting table. The whole image now
lies in one old port, so we can continue at a strictly earlier stage.
Both window subgroups embed at each step.

In a class-\(c\) group, \(c\) consecutive conjugates of an element by one fixed letter
generate the full two-sided orbit. Indeed, expanding \(e_c(g,h) = 1\) as a word in
\(g,g^h,\ldots,g^{h^c}\), we see that each extreme occurs once with exponent \(\pm 1\) by the recursion,
so one can solve in either direction. Thus in the model the middle \(c\) values generate both
windows. Injectivity separately on the two windows gives the same conclusion in \(G\). This
proves the assertion.
\end{proof}

In particular \(\nu = c+1\) is a uniform upper bound on
Coulon's invariant in \cite[Definition~3.38]{c16} (Definition~3.40 in print).
We record the argument also for a loxodromic test element, as in his
Proposition~3.39 (Proposition~3.41 in print). If \(h\) is loxodromic and the conjugates
indexed by \(0,\ldots,\nu\) generate an elementary subgroup, then \(g\) and \(h\) generate an
elementary subgroup. If \(g\) is torsion its conjugates generate a finite subgroup, so this
follows from the assertion. If \(g\) is loxodromic, already \(g\) and \(g^h\) in an elementary
group imply that \(h\) preserves the two endpoints of \(g\).

\subsection{The reflected path}

Let \(r_0 \ge 3c\). Along the path labelled by the fully expanded formal
word \(W_{r_0}(a,b)\), the initial mark is \(t\) and the mark at each
position is \(t^u\), where \(u\) is the prefix ending there, possibly
empty. We assume that all marks lie in a finite subgroup \(F\), with
no finiteness assumption on \(\langle F,a\rangle\) or \(\langle F,b\rangle\).

Every vertex is on exactly one \(b\)-edge, where \(b^{-1}\) is a \(b\)-edge traversed
backwards. We label its two ends \(L\) and \(R\) in the forward direction. Since \(b\) and
\(b^{-1}\) alternate after omission of the \(a\)-letters, the \(R\) end is internal, with its
other edge an \(a\)-edge between two \(R\) ends. We mark \emph{both} ends of this \(b\)-edge with
\(S\) or \(D\) according as that \(R\) end is the source or destination of its adjacent
\(a\)-edge in the forward direction of \(a\). The four classes are \(\mathrm{LS}\),
\(\mathrm{LD}\), \(\mathrm{RS}\), \(\mathrm{RD}\).

\begin{lemma}[Four position classes]
There is a homomorphism from the group \(H\) of the marks into a group in \(\mathcal V\)
taking the marks to the corresponding positions of a path \(T^u\) with letters \(A_1,B_1\) in
that group. It is injective on each of the four subgroups generated by all the marks in one
class.
\end{lemma}
\begin{proof}
As in the one-letter case, we lift the marked subgroup, now with
a separate table for each letter. If both tables are internal in
\(Q\), the assertion follows at once. Otherwise every individual mark is old in
\(Q\), since the marks are conjugate in the ambient group and a nonempty
external table has old source. Again an axial \(Q\) would make \(H\) old.
In a pair \(Q\), if the \(b\)-table is external, all \(L\) values lie in one port and all
\(R\) values in one port. If only the \(a\)-table is external, the \(\mathrm{RS}\) values lie
in one port and the \(\mathrm{RD}\) values in one port. Their \(L\) partners are obtained by a
common conjugation in \(Q\), so each of the two \(L\) classes is in a port as well.

Since the retraction \(r\) of Section~3.2 is a homomorphism, it
preserves the internal tables. For an external table the conjugations on the source
and target ports compose with the original conjugation to give a single
conjugator for the entire table. The marked image lies in one old port,
so we can repeat the argument at a strictly earlier stage. Throughout
this descent the four specified subgroups embed separately.
\end{proof}

\subsection{Saturation}

\begin{definition}
For a finite subgroup \(F\) and letters \(a,b\), define the subgroup
\[
 K_r(F)=\{t\in F\mid t^u\in F\text{ for every prefix }u\text{ of }W_r(a,b)\}.
\]
\end{definition}
\begin{proposition}[Saturation]
The subgroup \(K_r(F)\) is constant for \(r \ge 3c\). It is normalized by \(a\) and by every
\(W_j\) for \(j \ge c\), all of which act identically on it.
\end{proposition}
\begin{proof}
The prefix conditions express \(K_r(F)\) as an intersection of subgroups. To prove
stabilization we recover the partial conjugations from the four classes. In the four-class
model \(W_c(A_1,B_1)=A_1\). We decompose \(W_{r_0}\) into copies of \(W_c\) and its inverse,
separated by individual \(a\) or \(a^{-1}\). The word of blocks is \(W_{r_0-c}\) with \(b\)
now standing for \(W_c\). A positive letter or block gives a step
\(+1\) and a negative one a step \(-1\). In \(W_k\) the sets of starting heights, in increments of \(2\), are
\[
 \begin{array}{c@{\quad}l@{\qquad\qquad}c@{\quad}l}
 b & 0\text{ through } k & b^{-1} & 2\text{ through }k+1\\
 a & 1\text{ through } k & a^{-1} & 3\text{ through }k+1.
\end{array}
\]
Each range ends at the last allowed parity and is empty if the upper
limit is too small. In passing to the next index, we retain the old
starts and insert an \(a\) at height \(1\). Each start \(h\) of sign
\(e = \pm 1\) also gives a start \(h+1+e\) for the inverse letter.
This yields precisely the four progressions displayed above.

For example, the word \(W_2\) and the classes of its eight vertices are
\[
 \mathrm{LS}\xrightarrow{\ b\ }\mathrm{RS}
 \xrightarrow{\ a\ }\mathrm{RD}\xrightarrow{\ b^{-1}\ }\mathrm{LD}
 \xrightarrow{\ a\ }\mathrm{LD}\xrightarrow{\ b\ }\mathrm{RD}
 \xrightarrow{\ a^{-1}\ }\mathrm{RS}\xrightarrow{\ b^{-1}\ }\mathrm{LS}
\]
The middle \(a\) in this example connects two \(\mathrm{LD}\) positions. It is important to
distinguish such letters inside a block from the \(a\)-letters between complete \(W_c\)
blocks.

The four position classes within a positive copy of \(W_c\) are independent of the copy.
Indeed the defining \(R\) edge and its neighboring \(a\)-edge are internal to the copy. Both
ends of \(W_c\) have mark \(\mathrm{LS}\) for \(c \ge 2\), by its initial and final letters
and their neighbors. Reversing the path preserves the marks of corresponding vertices. Thus
both ends of intervening \(a\)-edges are \(\mathrm{LS}\).

For a fixed formal prefix \(u\) of \(W_c\), write \(u'\) for its model value. In \(c\)
positive copies starting at heights \(0,2,\ldots,2c-2\) we see
\[
 T^{A_1^{2i}u'},\qquad 0\le i<c.
\]
They generate a subgroup containing \(T^{A_1^j u'}\) for every integer \(j\), by the
one-letter orbit calculation in the model applied to \(A_1^2\), since \(p\) is odd. Each of
these last elements therefore has a unique lift in the specified class subgroup, and that lift
belongs to the subgroup of the \(c\) chosen original marks. At the empty and full prefixes
these are the \(\mathrm{LS}\) lifts of \(T^{A_1^j}\) and \(T^{A_1^{j+1}}\) respectively.

For any edge inside \(W_c\) the corresponding original letter or inverse carries the indicated
lifts on its starting side to those on its ending side for \emph{all}
\(j\). Indeed it does so on the \(c\) chosen generators. Conjugating an
expression in these generators determines the result uniquely by injectivity
on the ending class. For the separate positive \(a\)-steps at heights
\(1,3,\ldots,2c-1\) the same argument shows that \(a\) carries the \(\mathrm{LS}\) lift at
\(j\) to that at \(j+1\).

Thus from each such \(\mathrm{LS}\) lift one can traverse \(W_c\) or \(a\), advancing by one
with all intermediate values in \(F\). Inverses traverse the reverse paths. By the recursion
this works for every \(W_j\) with \(j \ge c\). When acting on these lifted values, \(a\) and
each \(W_j\) with \(j \ge c\) thus have the same effect. The original starting \(t\) is the
\(\mathrm{LS}\) lift at zero. Every lift of this orbit itself passes the entire \(W_{r_0}\)
test. Consequently the images of \(t\) under conjugation by each of \(a\), \(W_j\) and their
inverses belong to \(K_{r_0}(F)\), proving normalization in both directions. The full
conclusion now follows by taking \(r_0 = 3c\) and using prefix inclusion.
\end{proof}

\subsection{Products of aligned rotations}

When two axes nearly reverse direction, the following products will
relate rotations about one apex to rotations about a translate of it.
Let \(h_{i+1} = h_i a
h_i^{-1}\) and put \(s_i = a^{i+1} h_i a^{1-i}\),
using a left action. The first identity follows by substitution and the
second by applying the first twice and cancelling \(s_i^{-1}\) against
the adjacent \(s_i\).
\begin{equation}\label{eq:1}
 s_{i+1} = a s_i a s_i^{-1} a,\qquad s_{i+2} s_i = a (s_{i+1} s_i) a^{-1}.
\end{equation}
\begin{lemma}[Aligned rotations]
Suppose \(a\) is loxodromic. Eight successive \(s_i\), starting at \(i = 0\), cannot all be
new elements fixing one apex \(v\) of the last step. Here an element is new if its cyclic
subgroup is new.
\end{lemma}
\begin{proof}
Suppose all eight elements are new and fix the same apex. We shall
use the fact that certain products of these elements lie in old subgroups.
Indeed, let \(Q = \Stab (v)\), \(P_{-} = Q \cap a^{-1}Qa\) and
\(P_{+} = Q \cap aQa^{-1}\). Both intersections are old since \(a\)
moves \(v\). We put
\[
 u_i = s_{i+1} s_i,\qquad v_i = s_{i+2} s_i.
\]
For \(i = 0,\ldots,5\), \eqref{eq:1} gives \(u_i\) in \(P_{-}\) and \(v_i\) in \(P_{+}\). For
\(i = 0,\ldots,4\),
\begin{equation}\label{eq:2}
 s_{i+1}^2 = u_i v_i^{-1} u_{i+1}.
\end{equation}
Thus \(s_1,\ldots,s_5\) lie in \(\langle P_{-},P_{+}\rangle\) by odd order. In an axial \(Q\)
both intersections lie in \(K\), contradicting newness. Thus \(Q\) is a
pair stabilizer. Under the projection from \(Q\) to \(U\), the two
intersections have images in coordinate subgroups. If one
image is trivial or both lie in the same coordinate subgroup, \eqref{eq:2} gives a
contradiction. Write \(X_1,Y_1\) for generators of the two distinct nontrivial images in that
order.

If \(X_1,Y_1\) commute, the centralizer calculation and the independent degree-one coordinates
imply that, after replacing \(Y_1\) by a power, \(Y_1 = X_1z\) is conjugate to \(X_1\) with
\(z\) central. If \(X_1^g = X_1z\), every \(X_1^j z^k\) with \(j\) nonzero modulo \(p\) is
conjugate to \(X_1^j\) by \(g^{k/j}\), with the division in the prime field. Hence all five
new elements must project into \(\langle z\rangle\). Then \(u_1,u_2,v_1\) project trivially,
contradicting \eqref{eq:2}.

Otherwise \(\langle X_1,Y_1\rangle\) modulo its third lower central subgroup is the Heisenberg
group of order \(p^3\). The commutator survives by nilpotence, is central there, and has order
\(p\). Indeed equality of the second and third lower central subgroups would force both to be
trivial. The two generators are independent modulo commutators since a finite \(p\)-group with
cyclic abelianization is cyclic (or use the commutator pairing in this class-two quotient).
We use coordinates with \(X_1 = (1,0,0)\), \(Y_1 = (0,1,0)\) and product
\[
 (x,y,z)(d,e,f) = (x+d, y+e, z+f+xe-yd).
\]
This choice uses \(p\) odd. Write \((x_i,y_i,z_i)\) for the images of \(s_1,\ldots,s_5\). The
products \(u_i\), \(v_i\) give, whenever their two indices lie in \(1,\ldots,5\),
\[
 \begin{aligned}
 y_{i+1}&=-y_i,                  &x_{i+2}&=-x_i,\\
 z_i+z_{i+1}&=-(x_i+x_{i+1})y_i, &z_i+z_{i+2}&=2x_i y_i.
\end{aligned}
\]
Two adjacent equations give \(z_{i+2} = z_i+2x_{i+1} y_i\). Hence \(z_i = (x_i-x_{i+1})y_i\)
for \(i = 1,2,3\). Substitution in the adjacent equations gives \((x_i-x_{i+1})y_i = 0\) for
\(i = 1,2\). Either all the \(y\)-coordinates vanish or all the \(x\)-coordinates vanish,
since \(x_3 = -x_1\). In the first case \(v_1\) already has trivial image in \(U\), because
the class-two map is injective on \(\langle Y_1\rangle\). In the second case \(u_1,u_2\) have
trivial image in \(U\). In either case \eqref{eq:2} puts the image of \(s_2\) into a
coordinate subgroup, the final contradiction.
\end{proof}

\section{Metric estimates before a quotient}

\begin{definition}
In the rest of the proof \(X\) is proper, geodesic and \(D\)-hyperbolic. Distances are
measured in \(X\) unless another space is specified. Write
\[
 \begin{aligned}
 d_g(z)&=d(z,gz), &d_S(z)&=\sup_{g\in S}d_g(z),\\
 \lambda(S)&=\inf_z d_S(z), &\tau(g)&=\lim_{k\to\infty}\frac{d(z,g^kz)}{k}.
\end{aligned}
\]
Write \(\lambda(g,h)=\lambda(\{g,h\})\) for the energy of the pair. The stable length \(\tau\)
is zero on torsion. The defining limit exists by subadditivity and is independent of \(z\) by
the triangle inequality. In particular \(\tau (g) \le \inf_z d_g(z)\), so lower bounds on
stable length suffice for the displacement hypothesis in Section~2.1. We also have \(\tau
(g^j) = |j| \tau (g)\). By an axis of a loxodromic \(g\) we mean any geodesic line with its
two ideal endpoints. It need not be invariant.
\end{definition}

\subsection{Elementary comparisons}

We first collect the geometric estimates used throughout the induction. By the four-point inequality, geodesic triangles are
\(4D\)-slim, quadrilaterals are \(8D\)-slim and
\[
 d(z,[x,y]) \le (x\mid y)_z + 4D.
\]
Two lines with the same ordered ends are at Hausdorff distance \(\le 8D\), for instance by the
line comparison preceding Lemma~2.21 of Coulon. The displacement along a geodesic segment is
at most the maximum of its endpoint displacements plus \(2D\), by applying the four-point
inequality to its endpoints, a point of it and its image.

If \(p\) is a closest point to \(x\) in an \(\alpha\)-quasiconvex set \(C\) then \((x\mid q)_p
\le \alpha\) for \(q\) in \(C\). An error \(e\) in the closest point adds at most \(e\) to
this bound. If \(p,q\) are closest points to \(x,y\) respectively and \(d(p,q)>2\alpha +2D\),
then
\begin{equation}\label{eq:3}
 d(x,y) \ge d(x,p)+d(p,q)+d(q,y)-4\alpha -2D.
\end{equation}
Indeed \((p\mid y)_q \le \alpha\) gives \((q\mid y)_p \ge d(p,q)-\alpha\).
The claim follows from the product inequality at \(p\) and \((x\mid q)_p \le \alpha\).
In particular the projections of two points onto a line are separated
by at most the distance between the points plus \(30D\), for any choices of
projections. A point of the line within \(e\) of being a closest point has distance \(\le
e+30D\) from a closest point.

\begin{lemma}[Broken paths]
Let \(q\ge0\). For \(z_0,\ldots,z_k\) suppose consecutive distances are \(>10(q+D)\) and \((z_{i-1}\mid
z_{i+1})_{z_i} \le q\). Every subchain has endpoint distance at least its summed lengths minus
\(2(q+D)\) per internal vertex. Each vertex is within \(q+10D\) of the corresponding full
chord. The conclusions involving only distances and products also hold in a hyperbolic length
space.
\end{lemma}
\begin{proof}
We estimate the Gromov products along the path, first from one end
and then from the other. Inductively \((z_0\mid z_{i+1})_{z_i} \le q+D\),
since \((z_0\mid z_{i-1})_{z_i}\) is at least the preceding step length
minus \(q+D\). Summing the resulting distance inequalities gives the
length estimate. The reverse induction and one more application of the
product inequality give \((z_0\mid z_k)_{z_i} \le q+2D\), hence the
bound on distance to the chord. The argument applies to every subchain.
Only the steps between two internal vertices need to be long for the
product bound. At the first turn the bound is a hypothesis, and at the
last there is no further induction step.
\end{proof}

If \(g\) fixes each ideal end of a line \(\gamma\), parametrized by arc length and oriented
positively for \(g\) when it is loxodromic, then for any integer \(k\),
\begin{equation}\label{eq:4}
 d(g^k\gamma (t),\gamma (t+k\tau (g))) \le 200D.
\end{equation}
To see this, we project \(g^k\gamma (t)\) onto \(\gamma\), with coordinate
\(f_k(t)\). The two lines are within \(8D\). Differences of parameters in absolute value are
therefore preserved to \(16D\). Comparing each of \(t\) and \(0\) with a point far toward the
positive end gives \(|f_k(t)-t-f_k(0)| \le 32D\). The numbers \(f_k(0)\) are additive up to
\(60D\), by composition. For each \(k\) we compare with \(f_{\ell k}(0)/\ell\) and let \(\ell\)
tend to infinity, using the definition of the stable length and the orientation. This proves
\eqref{eq:4}. Projection of \(gx\) to \(\gamma\) differs from the projection of \(x\) shifted
by \(\tau (g)\) by at most \(500D\), by \eqref{eq:3} and \eqref{eq:4}. If \(\tau (g) \ge
1000D\), \eqref{eq:3} now gives
\begin{equation}\label{eq:5}
 d_g(x) \ge 2d(x,\gamma)+\tau (g)-2000D.
\end{equation}
A finite group of isometries has a point moved by at most \(10D\) by
every element. Indeed, each point of a finite orbit lies within half
the diameter plus \(2D\) of the midpoint of a diameter. The four-point
inequality gives the claim for this midpoint. If \(y\) is moved by at
most \(e\) by each element of \(S\) and \(x\) by at most \(d\), the point \(z\) of \([x,y]\)
at distance \(d/2+e+10D\) from \(x\), or \(y\) if the segment is shorter, satisfies
\begin{equation}\label{eq:6}
 d_S(z) \le 3e+4D.
\end{equation}
Indeed for \(g\) in \(S\) we have \((x\mid gx)_y \ge d(x,y)-(d+e)/2\) and \((gz\mid gx)_y \ge d(y,z)-e\).
Taking products at \(y\) along \(z,x,gx,gz\) proves the bound.

\subsection{Individual displacement sets}

For an element \(g\) of the acting group we put \(k = \tau (g)+10000D\) and let \(F_g=\{z\mid
d_g(z)\le k\}\). The estimates below hold for any larger \(k\). The open sublevel set is
nonempty by \eqref{eq:4} or a finite center. We have
\begin{equation}\label{eq:7}
 d(z,F_g) \le \max (0,(d_g(z)-k)/2) + 30D.
\end{equation}
If \(z\) lies outside the closed sublevel, let \(p\) be a point of the open
sublevel within \(e\) of realizing its distance from \(z\). Then \(d_g(p) \ge k-2e\), since a shorter
displacement allows motion toward \(z\) while staying in the open sublevel. The segment
\([p,gp]\) lies in the open sublevel. The displacement at \(w\) on the segment is bounded by
\(d(w,gp)+d(gp,gw) = d(p,gp)\). Thus \(p,gp\) are \(e\)-approximate projections of \(z,gz\) on
that segment. The proof of \eqref{eq:3}, using \(\alpha = 4D+e\), gives \eqref{eq:7} on
letting \(e\) go to zero. In particular the sets \(F_g\) are \(50D\)-quasiconvex, by the
segment displacement inequality and \eqref{eq:7}.

\begin{lemma}[Growth of pair energy]
For \(g,h\) with common stable length \(t\), set \(k = t+10000D\). If \(\lambda = \lambda (g,h)>k\), then
\begin{equation}\label{eq:8}
 \lambda -k \le d(F_g,F_h) \le \lambda -k+60D.
\end{equation}
For \(t \le s/100\) and \(\lambda \ge s\) we get
\begin{equation}\label{eq:9}
 \tfrac32\lambda \le \lambda (g,hgh^{-1}) \le 3\lambda.
\end{equation}
\end{lemma}
\begin{proof}
The distance between the two displacement sets measures the excess
of the energy over the common threshold. Bounding both displacements
at the midpoint of a segment joining the sets and then taking the
infimum over its endpoints gives the lower bound in \eqref{eq:8}. For the
upper bound we apply \eqref{eq:7} to points approaching the infimum
in the definition of \(\lambda\).

We turn to the lower bound in \eqref{eq:9}. Write \(F = F_g\), \(C = F_h\), \(d = d(F,C)\),
and choose \(x\) in \(F\), \(y\) in \(C\) with \(d(x,y) \le d+D\). We have \(d(x,hx) \ge
2d+k-60D\) by \eqref{eq:7}, and \(d(y,hx) \le d+D+k\). Hence \((hx\mid y)_x \ge d-40D\). For
\(z\) in \(F\), \((z\mid y)_x \le 51D\). Thus \((z\mid hx)_x \le 52D\), using \(d \ge \lambda
-k\). The same estimate at \(hx\) holds with \(x\) and \(hx\) interchanged and \(z\) replaced
by \(hz'\) for \(z'\) in \(F\). This follows by using \(h^{-1}\) at \(x\) and translating. The
product inequality across \([x,hx]\) gives \(d(z,hz') \ge d(x,hx)-220D\). This is the
three-step distance bound with middle step \([x,hx]\) and adjacent products at most \(52D\).

Now \(F_{hgh^{-1}} = hF\). For any point moving by at most \(u\) under both \(g,hgh^{-1}\),
\eqref{eq:7} bounds \(d(F,hF)\) by \(\max (0,u-k)+60D\). In particular \(u \ge 2d+2k-340D \ge
2\lambda -340D\), giving the lower estimate in \eqref{eq:9}. The upper estimate follows at any
point by multiplying the three letters. The estimate uses only the individual letters, even
when some other powers turn through very small angles.
\end{proof}

\subsection{Acylindricity at variable distance}

\begin{proposition}[Variable displacement]
Assume Section~3.2 holds for the history of \(G\). Suppose at scale \(b_0\) we have
\begin{equation}\label{eq:10}
 \diam\{z\mid d_S(z)\le b_0\}\le A
\end{equation}
whenever \(S\) generates a non-elementary subgroup. Then at any scale \(d \ge 0\) the
corresponding bound is \(B(d)\) from Section~2.2.
\end{proposition}
\begin{proof}
Our argument uses conjugates of a commutator as in
Coulon's Proposition~3.41 in \cite{c16} (Proposition~3.44 in print).
Here the bound must hold for an arbitrary set of isometries, uniformly in \(p\).
Suppose two points moved at most \(d\) by \(S\) bound a segment \(\gamma\) of length \(\ell >
B(d)\), parametrized from \(0\) to \(\ell\).

On the interior of this segment we can assign a signed shift. Any isometry moving the endpoints at most \(a\)
acts to within \(100D\) as a translation by a number of absolute value \(\le a+10D\) on the
part at distance \(\ge 5(a+100D)\) from both ends, when this part is nonempty. Indeed points
on the image at distance \(> a+10D\) from its ends project within \(8D\) to the segment by
thin quadrilaterals, and the projected coordinate differs from its original parameter by \(\le
a+8D\). We use as reference the projection corresponding to the parameter \(2a+100D\).

On the indicated trimmed interval all projections are to the right of this reference
projection, since the original separation is greater than \(2(a+8D)\). Differences from the
reference parameter are therefore preserved with their signs up to \(16D\), giving the common
shift.

We trim \(30(\nu +10)(d+b_0)\) from each end, where \(\nu
=c+1\).
If all shifts of elements of \(S\) have absolute value at most \(10000D\),
the remaining interval contradicts \eqref{eq:10}. Otherwise an element
\(g\) with larger shift is loxodromic. At a middle point \(z\) the
consecutive orbit steps have length within \(100D\) of the absolute shift and \(d(z,g^2z)\) is
within \(200D\) of twice that number. Thus the orbit is unbounded by the broken-path estimate
applied to all translates. By non-elementarity some \(h\) in \(S\) lies outside \(E(g)\). The element \(u =
(hg)^{-1}gh\) moves middle points by at most \(400D\), by comparing the two orders of the
shifts.

More precisely the same calculation works for \(u\) at the points obtained by shifting the
middle parameters by any amount at most \(\nu d+10D\). For \(0 \le i \le \nu\) the isometry
\(g^i\), considered \emph{as a single isometry}, moves the original endpoints at most \(i\cdot
d\). By the same shift observation each \(g^iz\) is within \(100D\) of one of these shifted
points. Consequently each \(g^{-i}ug^i\) moves all middle points by at most \(600D\). This
interval has length \(> A\). By \eqref{eq:10} these conjugates generate an elementary
subgroup. By Section~4.1, \(g,u\) generate an elementary subgroup. Since \(u =
g^{-1}h^{-1}gh\), this places \(h^{-1}gh\) in \(E(g)\). Its endpoints are the
\(h^{-1}\)-images of the endpoints of \(g\), impossible since \(h\) is outside \(E(g)\). This
proves the assertion.
\end{proof}

\section{Passing through a cone quotient}

To iterate the construction we need the following estimates on \(X\)
in addition to \eqref{eq:10} and the hyperbolicity bound \(D\).

\begin{itemize}
\item Every loxodromic \(g\) has \(\tau (g) \ge j_0\). For any axis \(I\) of \(g\),
\begin{equation}\label{eq:11}
 d(x,I) \le d_g(x)/2 + W.
\end{equation}
\item If \(S\) generates a finite subgroup \(F\), then
\begin{equation}\label{eq:12}
 d_F(x) \le d_S(x) + 3\rho.
\end{equation}
\item For every \(g\), either
\begin{equation}\label{eq:13}
 d_g(x)\le d_{g^2}(x)+10W\qquad\text{for every }x,
\end{equation}
or \(g\) is new at the most recent step, fixing a unique apex \(v\), with
\begin{equation}\label{eq:14}
 d(x,v)\le\rho+d_{g^2}(x)/2+W\qquad\text{for every }x.
\end{equation}
\end{itemize}
In particular, for every group element,
\begin{equation}\label{eq:15}
 d_g(x) \le d_{g^2}(x) + 4\rho.
\end{equation}
We first consider the case of an empty filling, where \(X' = \varepsilon
X\). In this case we require that there be no loxodromics of stable length \(\le T\). The
group is unchanged, all finite subgroups are old and \eqref{eq:10} on the new space follows
from \(\varepsilon B(b_0/\varepsilon) \le A\). Equations \eqref{eq:11} and \eqref{eq:12}
rescale immediately, and \eqref{eq:13} follows from rescaling \eqref{eq:15} since
\(4\varepsilon \rho < W\). The lower stable-length bound follows from \(\varepsilon T > j_0\).

For a nonempty filling we apply the cone theorem of Section~2.1 to
\(Z = \varepsilon X\) with \(\delta = \varepsilon D\). Sections~7--8 verify the hypotheses of the next
proposition for the ordinary fillings. The initial filling in
Section~\ref{sec:perfect} uses the cone theorem directly.

\begin{proposition}[Passage to the next stage]\label{prop:passage}
Assume the following three conditions on the filling.
\begin{enumerate}
\item For each member of the family, \(\Stab (Y) = E\) is as in Section~3.3, \(N\) is its
indicated kernel, and \(Y\) contains an axis of each loxodromic of \(E\). The small
cancellation hypotheses hold.

\item Every loxodromic element of \(E\) whose image in \(Q = E/N\) lies in a port, or in \(K\)
for axial type, has stable length at least \(10\pi \sinh \rho\) in \(Z\). We include the
identity among such images. Refer to these subgroups defined algebraically in \(Q\) as the
designated subgroups until the old subgroup assertion is proved.

\item Every loxodromic element of \(G\) of stable length at most \(T\) in \(X\) is sent to a
finite-order element. There are at least two distinct cones upstairs.
\end{enumerate}
Under these hypotheses the quotient is non-elementary, preserves
the assertions of Section~3.2 and satisfies the stable-length bound,
\eqref{eq:10}--\eqref{eq:12}, the alternative \eqref{eq:13} or
\eqref{eq:14}, and hence \eqref{eq:15}, all with the same constants.
\end{proposition}

Let \(\varphi\) be the quotient map from \(G\) to \(G'\). We refer to
\(\dot Z\) as the space upstairs and to \(X'\) as the space downstairs.
Throughout this section distances on the base \(Z\) are measured in
the \emph{rescaled} metric.

\subsection{Lifting small displacements}

We shall lift small displacements away from the apices and compare the
lifts on either side of a cone. For \(b = b_0\) or \(b_1\) put
\(r_b = \rho -100b\). We call a point outside the open balls of
radius \(r_b\) about the apices \emph{exterior at \(b\)}. Every lift
of such a point lies within \(100b\) of the base. Indeed the distance
to the set of apices is unchanged in the quotient, since this set is
\(J\)-invariant.

Once we fix a lift of an exterior point, each element of \(G'\) moving
the point by at most \(10b\) has a unique lift with the same displacement
there. Existence follows from the quotient metric and the ball isometry
of Section~2.1. Any other lift moving the chosen point by at most \(50b\)
must coincide with it, by the lower
bound for displacements by \(J\). Products agree whenever the summed movements are at most
\(50b\) and the resulting element moves the point by at most \(10b\). Along a continuous
exterior path where the displacement remains \(\le 10b\) the small lift stays constant as the
path is lifted. Indeed a given lift still has displacement \(< 50b\) on a neighborhood by
continuity, so agrees there with every preferred lift.

At a radial projection to \(Z\) the small lift moves the projected point by at most \(C(b)\),
since the distance in \(\dot Z\) there is at most \(210b\), and \(\pi \sinh (105b) < C(b)\).
At a point on the sphere of radius \(r_b\) about \(v\), such a lift belongs to the stabilizer
\(E\) of the apex over \(v\) in its cone chart. Otherwise its movement there would be at least
\(200b\) by apex separation.

Two points on this sphere admit lifts in the same cone. Indeed, for
a fixed lift of \(v\), the quotient metric gives a preimage of each
point at distance \(< \rho\) from that lift. By separation, every
other translate of the chosen apex is farther from the preimage.
Thus both preimages lie in this cone at the prescribed radius.

Every finite subgroup of \(G\) embeds under \(\varphi\). Indeed, it has
a center in \(Z\) moved by at most \(10\varepsilon D\) by all its elements,
so the displacement bound for \(J\) on the base gives injectivity.
Conversely, if a finite subgroup of \(G'\) moves an exterior point by
at most \(10b\) as a whole, uniqueness for products gives an isomorphic
finite lift. A center in \(X'\) therefore shows that every finite subgroup
is old or fixes an apex. In the interior of one of the balls, all elements
moving the point by \(\le 10b\) fix the corresponding apex.

A new subgroup cannot fix two apices. Indeed, on the geodesic joining the two the entire
subgroup moves points at most \(2D\). Its crossing of the first sphere of radius \(r_b\) is
exterior, so the subgroup lifts. This proves uniqueness and the required restriction on
conjugators of new subgroups. In particular all finite subgroups are in \(\mathcal V\).

\begin{proposition}[Lifting marked subgroups]
For either choice \(b\in\{b_0,b_1\}\) the following assertions hold.

\begin{itemize}
\item Old subgroups of an apex group \(Q\) are precisely the subgroups of its designated subgroups.

\item All marked maps by conjugation between old subgroups lift as in Section~3.2.

\item If a set \(S\) generating an old finite subgroup moves an exterior point at \(b\) by at
most \(5b\), its small lifts generate a finite group. With any marking by an old lift of the
subgroup, the identifications on the generators are induced upstairs by one conjugation.
\end{itemize}
\end{proposition}
\begin{proof}
Let us follow the marked generators along a geodesic from the image
of a center of a marked finite lift in the base. For the first assertion
the other endpoint is the specified apex fixed by the subgroup, and for
the others it is the prescribed exterior point. We compare the lifts
each time the geodesic crosses a ball about an apex. Each generator moves both
endpoints by at most \(5b\), hence every point by \(\le 6b\) by the
segment displacement estimate of Section~5.1.

Initially the small lifts are the specified finite generators. On exterior parts the lifts
continue unchanged. At an excursion into a ball the small movements force the generators to
fix that apex. The lifts on arrival belong to \(E\) and, inductively, generate a finite
subgroup there, so their images in \(Q\) lie in a common designated subgroup. This already
gives the first assertion at the last entrance when the destination is the apex.

If the geodesic leaves the ball, we lift the entrance and exit points into the same cone. The marked
small lifts at the exit again belong to \(E\). Each moves a common point of \(Z\) by at most
\(C(b)\), as shown above. These elements and their pairwise products have images in the same
designated subgroup. All the products move that point by at most \(2C(b)\) in \(Z\). By
condition \(2\) and \(2C(b) < 10\pi \sinh \rho\), they all have finite order.

In the axial case this puts all the elements in \(K\). In the pair case the projections to
\(C_p \ast C_p\) lie in a common conjugate factor or are trivial. Indeed two nontrivial
finite-order elements fixing distinct vertices of its tree have a product of infinite order.
They fix no incident edge, so the translates of the segment between the vertices under the two
successive turns form a line on which the product translates. Thus the exit lifts also
generate a finite group. The last paragraph of Section~3.3 now transports the entire marked
map by one conjugation in \(G\). Choices of a different lift of a point just conjugate by an
element of \(J\).

Only finitely many such comparisons are needed. Between visits to
distinct open balls the path has length \(\ge 200b\). From the first
entrance to the last exit of one ball before the next ball is visited,
we need only the two end charts, even if the path touches the sphere
repeatedly. The images in the apex stabilizer are the same marked elements throughout
this comparison. Indeed both choices of lift of each generator project to that generator, and
\(E/N\) maps injectively onto the stabilizer of the specified apex downstairs. This proves the
third assertion. In particular we have kept a single map on the entire generated group at
every passage.

The converse in the first assertion follows since the designated
subgroups have finite lifts in \(E\). For the second assertion the
endpoint is the image of a center of the other marked lift. Given a
conjugation downstairs, we first conjugate the initial lift by any
preimage of the conjugating element. Uniqueness at the final center
then identifies the map element by element. This completes the induction
step for the assertions on finite subgroups.
\end{proof}

\begin{lemma}[Lifting a string]
Suppose a pair \(a,h\) in \(G'\) and its successors \(h_{i+1} = h_i a h_i^{-1}\), \(h_0=h\), satisfy
\begin{equation}\label{eq:16}
 \lambda(a,h_i)\le s,\qquad \langle a,h_i\rangle\text{ non-elementary},
 \qquad 0\le i\le k.
\end{equation}
There are lifts \(A_1,H_0\) with \(H_{i+1}=H_i A_1 H_i^{-1}\) lifting
the whole string and with \(\lambda_X(A_1,H_i)\le U_0\) for every \(i\).
If \(A_1\) has finite order and \(h\) is conjugate to \(a\), then
\(H_0\) is conjugate to \(A_1\).
\end{lemma}
\begin{proof}
Since the successive pairs have a common letter, we must use the same
lift of this letter throughout the string. Let \(z_i\) be points
moved by at most \(2s\) by the respective pairs. At \(z_i\) the next
pair moves the point by \(\le 6s\), hence it moves every point of
\([z_i,z_{i+1}]\) by \(\le 6s+2D\). The entire path is exterior at
\(b_1\), since this pair cannot fix a common apex. As we lift the
successive segments, the three-letter product at each common endpoint
is the unique small lift. Thus the recurrence holds without any change
of conjugator. Radial projection to \(Z\) at each \(z_i\) gives the
bound \(C_1\), hence \(U_0\) in \(X\).

Suppose \(A_1\) has finite order and \(h\) is conjugate to \(a\).
Any lift of a conjugator carrying \(a\) to \(h\) conjugates
\(\langle A_1\rangle\) to a marked finite lift of \(\langle h\rangle\).
By the third assertion of the preceding proposition at \(z_0\) for the
singleton \(\{h\}\), its small lift \(H_0\) is conjugate to \(A_1\).
In all cases \(H_1\), when present, is conjugate to \(A_1\).
For an empty filling the group map is the identity and distances
are simply rescaled, so the same assertion holds.
\end{proof}

\subsection{Preserving the parameters}

To prove \eqref{eq:10}, suppose that \(S\) generates a non-elementary
subgroup downstairs and moves two points by \(\le b_0\). The geodesic
joining them is exterior at \(b_0\), since its points move by
\(\le b_0+2D\). The lifts of \(S\) along this geodesic generate a
non-elementary subgroup, since every image of a virtually cyclic group
is virtually cyclic. After radial projection of the endpoints to \(Z\),
Section~5.3 bounds their distance in \(Z\). Thus the original distance
in \(X'\) is at most
\[
 200b_0 + \varepsilon B(C_0/\varepsilon) \le A.
\]
For the stable-length bound let \(g\) be loxodromic downstairs. If \(\tau (g) \le D\), we put \(k
= \lceil D/\tau (g)\rceil\). At a point of an axis, all \(g^i\) with \(0 \le i \le k\) move by
\(\le 210D\) by \eqref{eq:4}. The point is exterior at \(b_0\). We lift the powers there.
By uniqueness they are the powers of the small lift \(t\) of \(g\), using one multiplication
at a time. This \(t\) is loxodromic of stable length \(> T\) in \(X\), by input condition
\(3\). Projecting to \(Z\) gives
\[
 k \varepsilon T < k \tau_Z(t) \le C_0.
\]
Since \(k \ge D/\tau (g)\), this gives \(\tau (g) > D \varepsilon T/C_0 \ge j_0\). Larger
lengths satisfy this directly.

For the remaining assertions a bound exponential in \(b_0\) would unnecessarily enlarge the
final index. We first prove two comparisons that are linear in \(b_0\). Write \(\dot d\) for
distance upstairs in the cone space \(\dot Z\) and take \(\delta = \varepsilon D\) on \(Z\).

\begin{lemma}[Chords of the base]
For \(B \ge 1\), if \(u,v\) are in \(Z\) and \(\dot d(u,v) \le B\), then
\[
 \dot d(u,w)\le 4B\qquad\text{for every }w\text{ on a geodesic }[u,v]\text{ of }Z.
\]
\end{lemma}
\begin{proof}
By Lemma~5.6 of Coulon there is a chain from \(u\) to \(v\) of cost
\(\le 5B/4\) in \(\dot Z\) with all intermediate points in \(Z\).
We shall compare the chord with the broken path in the base through
these points. Each step of the chain is measured in \(Z\) or in one
cone, with arbitrarily close approximation if an infimum is involved.
By Section~2.1 each cone step of cost \(a
\le 1/10\) can be replaced
by a base step of length at most \(\pi \sinh (a/2) \le 2a\). After we
combine consecutive base steps, the cost is at most \(5B/2\) and there
are at most \(26B\) steps, since at most \(25B/2\) cone steps remain.

We join successive points by geodesics in the base. For a retained cone step, any point on the
corresponding base geodesic is within \(3\delta\) of a point in \(Y\) by strong
quasiconvexity. Its distance in \(\dot Z\) from the start of that step is at most the cost of
the step plus \(14\delta\). Indeed the point in \(Y\) has intrinsic distance from the start at
most the original base separation plus \(11\delta\). The cone distance at equal radius
\(\rho\) is nondecreasing and \(1\)-Lipschitz in that intrinsic distance, directly by the
hyperbolic cone formula (see Appendix~A.1). Thus all the base geodesics are in the \(\dot
d\)-ball of radius \(5B/2+14\delta\) about \(u\). By successive \(4\delta\)-slim triangles the
base chord \([u,v]\) stays within \(104B\delta\) of their union in \(Z\). This proves the
comparison.
\end{proof}

\begin{lemma}[An axis upstairs]
If \(t\) is loxodromic in \(G\), \(u\) is in \(Z\) and \(\dot d(u,tu) \le 300b_0\), every
closest point \(p\) of \(u\) on an axis \(I_0\) of \(t\) in \(Z\) has
\[
 \dot d(u,p) \le 1300b_0.
\]
\end{lemma}
\begin{proof}
Let \(r = d_Z(u,p)\) be the distance to the axis. We shall show
that the projection lies close to the base chord joining the point
to its translate.
In \(Z\) we use \eqref{eq:5} for \(\tau_Z(t) \ge 1000\delta\) and the
rescaled \eqref{eq:11} for shorter lengths. In both cases
\[
 d_Z(u,tu) \ge 2r + \tau_Z(t) - 2\varepsilon W - 2000\delta.
\]
On the other hand \(d_Z(p,tu) \le r+\tau_Z(t)+200\delta\) by \eqref{eq:4}. It follows that
\((u\mid tu)\) at \(p\) in \(Z\) is \(\le \varepsilon W+1100\delta\). Thus \(p\) is within
\(1\) of the base geodesic \([u,tu]\), and the chord comparison gives the assertion.
\end{proof}

\paragraph{Width of a translation axis.} We can now prove \eqref{eq:11}. By \eqref{eq:5} it
suffices to consider \(g\) with \(\tau (g)<1000D\) downstairs. Let \(I\)
be any axis of \(g\) and suppose first that \(x\) satisfies \(d_g(x) \le b_0\).
The segment joining \(x\) to a point \(z\) of \(I\) is exterior at \(b_0\),
and \(g\) moves it by at most \(2b_0\). Its small lift \(t\) is loxodromic
because it projects to \(g\). Let \(x_0,z_0\) be the radial projections of the two lifts to
\(Z\). In \(\dot d\) each is moved by at most \(202b_0\) by \(t\).

On an axis \(I_0\) of \(t\) in \(Z\) choose a closest point \(p_0\) to \(z_0\) and a closest
point \(q\) to \(x_0\). For every integer \(i\) let \(p_i\) be the point of \(I_0\) at signed
distance \(i\tau_Z(t)\) from \(p_0\). By \eqref{eq:4} and the axis comparison, \(\dot
d(t^iz_0,p_i) \le 1300b_0+200\delta\). Consequently \(\dot d(p_i,p_{i+1}) \le 3000b_0\).
For some \(i\) the point \(q\) lies between these consecutive points.
The chord comparison gives \(\dot d(p_i,q) \le 12000b_0\), whence
\(\dot d(x_0,t^iz_0) \le 15000b_0\). Projecting downstairs, retracing
the two radial segments and applying \eqref{eq:4} at \(z\), we obtain
\(d(x,I) \le
20000b_0\). For arbitrary \(x\), the segment toward \(z\)
contains, at distance at most \(d_g(x)/2+2000D\), a point moved by
\(\le b_0\) by \eqref{eq:6}. Since \(W = 10^5b_0\), this proves \eqref{eq:11}.

\paragraph{Finite subgroups and squares.} We next prove \eqref{eq:12}--\eqref{eq:14}. Suppose
\(S\) generates a finite \(F\) and \(d_S(x) \le b_0\). We can assume \(S\) is nonempty.

\begin{itemize}
\item If \(F\) is old and \(x\) is exterior at \(b_0\), we lift \(S\) by Section~6.1. Let \(u\)
be the radial projection of the lift of \(x\) in \(Z\). Each lifted generator \(t\) satisfies
\(\dot d(u,tu) \le 201b_0\). The finite lifted group \(F_0\) has a
center \(y\) in \(Z\) moved by every element of \(F_0\) by \(\le 10\delta\).
Let \(t\) be a lifted generator maximizing \(d =
d_Z(u,tu)\). Traveling
from \(u\) toward \(y\) a distance \(d/2+20\delta\), stopping at \(y\)
if necessary, we reach a point \(w\). By \eqref{eq:6} all lifted
generators move \(w\) by at most \(34\delta\) in \(Z\). By
the rescaled \eqref{eq:12}, \(F_0\) moves \(w\) by at most \(34\delta +3\varepsilon \rho <
1\). Moreover \((tu\mid y)\) at \(u\) in \(Z\) is at least \(d/2-5\delta\). Thus \((tu\mid
w)\) at \(u\) is at least \(d_Z(u,w)-26\delta\), so \(w\) is within \(30\delta\) of
\([u,tu]\). The chord comparison gives \(\dot d(u,w) \le 1200b_0+30\delta\). Returning to
\(x\) yields \(d_F(x) \le 3000b_0\).

\item If \(F\) is new and \(x\) is exterior at \(b_0\), let \(v\) be its unique fixed apex.
We follow \([x,v]\) up to radius \(r_{b_0}\) about \(v\). It meets no other open ball of this
radius, since the generators move every point of it by \(\le b_0+2D\) and a second such ball
would give \(F\) a second fixed apex. We lift \(S\) along this part to the stabilizer \(E\) at
the lifted apex. The lifts cannot generate a finite group. By the two descriptions of \(E\),
some lift or product of two lifts is loxodromic. It moves the lift of \(x\) in \(\dot Z\) by
\(\le 2b_0\) and its radial projection by \(\le 202b_0\) in \(\dot d\). An axis in \(Y\) is
within \(\dot d\)-distance \(1300b_0\) of that projection by the axis comparison. Consequently
\[
 d(x,v) \le \rho + 1400b_0,\qquad d_F(x) \le 2\rho + 2800b_0.
\]
\item If \(x\) is inside an open ball of radius \(r_{b_0}\), \(F\) fixes that apex and
\(d_F(x) \le 2\rho\). If \(F\) is new this is its unique fixed apex.
\end{itemize}

For arbitrary \(x\), \eqref{eq:6} along the segment toward a finite center
gives \eqref{eq:12}. Indeed there is a point at distance at most \(d_S(x)/2+20D\)
with \(d_S \le 34D < b_0\). Returning from that point gives
\(d_F(x) \le d_S(x)+40D+2\rho +3000b_0\). For a new element \(g\) we apply
the same estimates to \(S=\{g^2\}\), which generates \(\langle g\rangle\)
by odd order. For arbitrary \(x\) we first move toward the fixed apex,
using \eqref{eq:6} with \(e=0\). This gives
\eqref{eq:14}.

For an old element \(g\) we need \eqref{eq:13} with an error independent of \(\rho\). Only the
case \(d_{g^2}(x) \le b_0\) inside a ball needs an additional argument, by \eqref{eq:6} toward
a finite center and the exterior estimate. Let the apex be \(v\) and let \(r = d(x,v)\). The
element \(g\) fixes \(v\) since \(g^2\) does. If \(r \le 10b_0\) the conclusion is immediate.
Otherwise let \((y,r)\) be a lift in the cone. The ball isometry at radius
\(2b_0\), valid since \(r > 10b_0\), gives a lift of \(g^2\) with
displacement at most \(b_0\). This lift \(t\)
belongs to \(E\), by apex separation since \(\rho -r \ge 100b_0\). The displacement is a cone
distance, at most \(b_0\). By the cone formula,
\[
 d_Y(y,ty) \le \pi \sinh \rho \cdot \sinh (b_0/2) / \sinh r.
\]
Indeed the angular cutoff cannot have been reached. Since \(g^2\) is old in \(Q\), input
condition \(2\) implies that \(t\) is finite-order. The power \(u=t^{(p+1)/2}\) lifts \(g\).
By \eqref{eq:12} upstairs and strong quasiconvexity,
\[
 d_Y(y,uy) \le d_Y(y,ty) + 3\varepsilon \rho + 8\varepsilon D.
\]
Inserting these bounds into the cone formula gives
\[
 \sinh (d_c((y,r),(uy,r))/2) \le (\pi /2) \sinh (b_0/2) + 1,
\]
so \(d_g(x) \le 2b_0\). This proves \eqref{eq:13} for old elements, also at arbitrary \(x\) by
\eqref{eq:6}. For a loxodromic \(g\) of length \(\ge 1000D\) we use \eqref{eq:4} for \(g\) and
\eqref{eq:5} for \(g^2\). For a shorter loxodromic we use \eqref{eq:4} and \eqref{eq:11} for the
common axis of \(g\) and \(g^2\). Both give \eqref{eq:13}. In particular \eqref{eq:15}
follows. All width and power estimates are now restored.

\subsection{Non-elementarity}

We first show that at least two apices remain distinct in the quotient.
Let two apices upstairs be at distance within \(D\) of the infimum over
distinct pairs. We join them by a path parametrized by arc length whose
length is within \(D\) of their distance. Every subpath also has length
at most its endpoint distance plus \(D\). After removing initial and
terminal pieces of length \(\rho
/4\), the remaining path stays at least
\(\rho /4-2D\) from all apices. For a third apex any
closer, one of the two original apices would be at distance at most half the path length plus
\(\rho /4\), contradicting the choice and separation \(\ge 2\rho\). It also stays far from the
two original apices, by the subpath bound.

The projection preserves distances on each subpath of length \(\le \rho /25\), by the ball
isometry assertion. The distance between the projected ends of the remaining path is at least
three quarters of its length. Indeed we subdivide the path into equal steps of lengths between \(\rho
/100\) and \(\rho /50\). Consecutive pairs of steps have total deficiency at most \(D\), so
the broken-path estimate applies. The projected ends are therefore more than \(\rho /2\)
apart. The two original apices cannot have the same image.

Each quotient apex stabilizer contains new elements, for example a generator modulo \(K\) in
an axial stabilizer or an element with both first coordinates nonzero in a pair stabilizer. If
the group were elementary all its torsion would lie in one finite group since there are no
involutions. That group would be new and would fix an apex, contradicting uniqueness for the
new elements at the two distinct apices. Thus the quotient is non-elementary. This proves
Proposition~\ref{prop:passage}.

\section{Pair subgroups at the scale \texorpdfstring{\(L\)}{L}}

We now construct the pair subgroups for the next filling. At the
beginning of the step we assume the assertions on finite subgroups,
the bounds \eqref{eq:10}--\eqref{eq:14} and the geometric action.
Until we explicitly rescale, lengths in Sections~7--8 are measured in
\(X\). We put
\[
 \ell_0 = L/2^m,\qquad R = 10^{20} \cdot 2^m \rho,\qquad M = 10^{20} R.
\]
In particular \(10^{10} M < \ell_0\), \(B(10M) < L/1000\) and \(B(2T+10^6D) < L/1000\). We use
these large margins to bound additive errors independently of the number of previous steps.

We consider all pairs \(a,b\) of torsion elements satisfying
\begin{equation}\label{eq:17}
 \ell_0 \le \lambda (a,b) \le 3\ell_0.
\end{equation}
For the two displacement sets of Section~5.2 with \(k = 10000D\),
let \(x,y\) be points in the respective sets realizing their distance
up to \(D\). We join them by a geodesic of length \(\ell\). By
\eqref{eq:8} we have \(|\ell -\lambda (a,b)| \le 20000D\).
Neither element is trivial. After the successive doublings the nominal
length of this bridge will be \(d=2^m \ell\), so \(0.99L \le d \le 3.01L\).

\subsection{The developed tree}

We begin with the tree of the abstract free product of two groups of order
\(p\) on \(a,b\). Its vertices are the left cosets of the factors, and
the edge labelled \(g\) joins the two cosets containing \(g\). For the
moment the letters in the tree are formal. We map each edge of length \(\ell\)
to the corresponding translate of \([x,y]\) under the homomorphism
to \(G\). A vertex may thus have several representatives, one for each
incident edge. They lie within \(4\rho\) of one another by \eqref{eq:12}.
The turn between any two distinct incident edges has small Gromov
product. Indeed \eqref{eq:7} gives \(d(y,ay) \ge 2\ell -30000D\). By \eqref{eq:12} applied to
a nonzero power \(a^i\) as generator,
\[
 d(y,a^iy) \ge 2\ell -5\rho,
\]
and the other endpoint has the identical estimate with \(a,b\) exchanged. This applies to
exponents of any size nonzero modulo \(p\).

We call a nonbacktracking path in this tree a \emph{row}. For any
choice of vertex representatives on its edges, consecutive distances
differ from \(\ell\) by \(\le 8\rho\) and the product at every internal vertex is \(\le 30\rho\), by
the preceding two-edge bound. Thus a \(k\)-edge row has endpoint distance between \(k(\ell
-100\rho)\) and \(k(\ell +100\rho)\), with the representatives on its first and last edges.
Every path vertex is within \(50\rho\) of its chord, by the broken-path estimate.

Each particular edge endpoint is within \(54\rho\) of the chord since the choice of
representative costs at most \(4\rho\). Thus every point of a path edge is within \(70\rho\)
of the chord by a thin quadrilateral. Conversely each point of the chord is within \(200\rho\)
of the edge images. Indeed, bridging the jumps of size at most \(4\rho\)
gives a continuous path within \(75\rho\) of the chord. For each point
of the chord there is a point on this path at the same distance from
the start. Projecting the latter onto the chord shows that the two
points lie within \(150\rho\) of one another. We can then reach an edge
at a cost of at most \(4\rho\). This argument applies to subrows of
arbitrary length.

We shall need two more precise comparisons, one for the parametrization
of a row and the other for the interiors of its edges.

\begin{itemize}
\item On a row of at most \(10^5 \cdot 2^m\) edges we measure the nominal
parameter \(t\) from zero, assigning length \(\ell\) to each edge.
The point at \(t\) lies within \(10^9 \cdot 2^m \rho\) of the point
of parameter \(t\) on the chord, using the nearer endpoint if the
parameter falls outside the chord. Indeed the distance from the start
to any vertex differs from its nominal parameter by at most \(100\rho\)
per preceding edge. At an interior point of the next edge the preceding
vertex gives the upper bound and the following vertex the lower bound.
The assertion follows from the proximity to the chord proved above.

\item The points at one third and two thirds of every edge are within \(20D\) of the chord.
The two actual ends of that edge are within \(60\rho\) of the chord. In the quadrilateral
using these two short connections, the indicated interior points are too far from either short
side, so they are within \(8D\) of the long side. Their distances along the chord from each of
its ends are at least \(\ell /4\), by the same vertex bounds. These assertions include the
first and last edges.
\end{itemize}

The free product maps injectively into \(G\). Indeed any cyclically reduced word of length \(k
\ge 2\) translates in the formal tree by \(k\) edges. The estimate for
arbitrarily long rows applied to its powers gives stable length at least
\(k(\ell -100\rho)\). The factors themselves
have order \(p\).

\subsection{The long edge and its kernel}

Let \(X_a\) denote the vertex of the \(a\)-factor in this abstract tree. Let \(B_0\) be the
starting edge from \(X_a\) to the \(b\)-vertex. Recursively let \(B_{j+1}\) consist of \(B_j\)
followed by \(W_j B_j\) traversed backwards. At the junction the two edges are distinct, since
\(W_j\) generates the stabilizer of the ending vertex of \(B_j\). This is true at \(j = 0\)
and follows inductively since the endpoint of \(B_{j+1}\) is \(W_j X_a\). At that endpoint the
vertex generator is \(W_j a W_j^{-1}\).

In particular \(B_m\) has \(2^m\) edges whose successive labels are precisely the prefixes of
\(W_{m-1}\), including the empty and full prefixes. Its endpoint representatives in \(X\) are
\(x\) and \(W_{m-1}x\). To see the prefix assertion directly, the first half has the old
labels through \(W_{m-2}\), and the second has those labels in reverse order left multiplied
by \(W_{m-1}\). The first label of that second half is \(W_{m-2}a\), and the rest undo
\(W_{m-2}\) letter by letter, as in \(W_{m-1}\). For instance \(B_2\) has labels \(1\), \(b\),
\(ba\), \(bab^{-1}\).

The translates of \(B_m\) under \(H = \langle a,W_m\rangle\) form a tree with edges of nominal
length \(d\), each subdivided into \(2^m\) original edges. Indeed both cyclic groups act
freely on the incident edge directions at their respective vertices. The natural map from
their abstract free product tree, with edges subdivided, is locally injective into the
original tree, so it is injective. Thus \(H\) is itself \(C_p \ast C_p\), each edge a unique
\(H\)-translate of \(B_m\), and the two cyclic vertex groups at any two adjacent vertices
generate \(H\). We call the subdivided edges of nominal length \(d\) the long edges. The two
types of long-edge endpoints are the \(H\)-orbits of \(X_a\) and \(W_{m-1}X_a\). These are
different types in the tree for \(H\) even though both are \(a\)-factor vertices in the
original free product tree. For every such edge we use the endpoint representatives of its own
translate of \(B_m\). At an incident edge these may change by at most \(4\rho\).

Let \(z,z'\) be the trisection points of \([x,y]\). By \eqref{eq:10} the set of finite-order
elements moving both points by at most \(b_0\) generates an elementary group, since \(\ell /3
> A\). They generate a finite subgroup \(F\), because all torsion of an elementary group lies
in one finite subgroup. By \eqref{eq:12} every member of \(F\) moves each of \(z,z'\) by at
most \(4\rho\).

The prefix description of the edge labels explains the choice
\(K = K_{m-1}(F)\) of Section~4.3. Each \(t\) in \(K\) moves the two test
points on \emph{every} edge of \(B_m\) by at most \(4\rho\), since the
conjugate to test is \(t^u = u^{-1}tu\) for the edge label \(u\).
By Section~4.3, \(a\), \(W_{m-1}\) and \(W_m\) normalize \(K\) and
act identically on it. Thus the same bound holds for the action of
\(K\) on the test points of all \(H\)-translates.

In fact the displacement is at most \(1000\rho\) on the entire
developed tree of long edges. Extending an edge in both directions,
we can bracket any point of it by two test points on that edge or its
neighbors. The chord between them comes within \(200\rho\) of the
given point by the broken-path bound for the row cut at the test points.
Indeed the terminal steps have length \(\ge \ell /3-4\rho\), and cutting such a step can
increase the adjacent product by at most \(4\rho\), by the triangle inequality and the
representative jump. One may choose the two bracketing points on different edges. The segment
displacement inequality gives the result.

Conversely, the displacements of just the two endpoints detect membership
in the kernel, even with the larger error needed for overlaps.

\begin{lemma}[Endpoint test]
Any \(g\) moving the two endpoints of a displayed long edge by at most \(M\) belongs to \(K\).
\end{lemma}
\begin{proof}
The two halves of the long edge allow us to rule out loxodromic
elements. By conjugation in \(H\) we may work with \(B_m\). Suppose
first that \(g\) is loxodromic. By proximity to the chord it moves
every point of the displayed \(B_m\) path by at most \(2M\). Both \(g\) and
\(W_{m-1}^{-1} g W_{m-1}\) move the endpoints of its first half by at most \(3M\), since
\(W_{m-1}\) takes that half onto the other half in reverse, with only the allowed endpoint
jumps. The distance between those endpoints is \(> L/3\).

By \(B(3M)\) the two elements generate an elementary subgroup. The unordered endpoints of
these two translations therefore agree, so \(W_{m-1}\) is in \(E(g)\) and preserves both ideal
ends. On the \(g\)-axis it moves points at most \(200D\) by \eqref{eq:4}, since it is torsion.
But \(x\) is at distance at most \(M/2+W\) from this axis by \eqref{eq:11}. This contradicts
the distance from \(x\) to \(W_{m-1}x\).

Hence \(g\) is torsion. By \eqref{eq:7}, each chord endpoint is within \(M\) of \(F_g\). On
the chord, beyond \(2M\) from either end, the displacement is at most
\(20000D\). Indeed the segment joining the nearby points of \(F_g\)
has small displacement by the segment inequality, and the claim follows
from a thin quadrilateral. The second refinement of Section~7.1 now gives displacement \(< b_0\) at both
test points of every constituent edge. The membership conditions defining \(K\) hold. This
proves the test.
\end{proof}

The intersection of \(H\) with \(K\) is trivial. It is a finite normal subgroup of \(H\), and
in the free product tree such a subgroup fixes the whole tree, since its fixed subtree is
invariant and the action is minimal. The edge stabilizers are trivial. Therefore
\[
 E = KH = K \rtimes H
\]
has precisely the form required for a pair filling in Section~3.3 with \(y_0 = W_m\) and \(w = W_{m-1}\). Each loxodromic
of \(E\) whose projection to \(H\) has cyclically reduced syllable length \(k\) satisfies
\begin{equation}\label{eq:18}
 k(d-R) \le \tau (g) \le k(d+R).
\end{equation}
In fact multiplication by the finite normal kernel does not change stable length, since the
powers differ by elements of a fixed finite set. The estimate follows
by applying the row bound to the tree of long edges. In particular
the infimum of loxodromic stable lengths in \(E\) lies between \(2(d-R)\)
and \(2(d+R)\).

\subsection{The bases of the cones}

For each candidate \(E\) let us consider the union of all geodesic lines
joining distinct points of its limit set. We denote the closed
\(10000D\)-neighborhood of this union by \(Y_E\). For a maximal infinite
elementary subgroup the same construction uses its two ideal endpoints.
Thus the choice depends only on the subgroup and is equivariant.

The union is \(100D\)-quasiconvex. Indeed a chord with ends on two such lines stays close to
the lines and a joining line between ideal ends, by a thin quadrilateral with two ideal
vertices (or by taking limits of finite quadrilaterals). Together with \(d(z,[x,y]) \le (x\mid
y)_z+4D\) this gives the assertion with room to spare. Thus \(Y_E\) is strongly quasiconvex by
Coulon's thickening lemma \cite[Lemma~2.21]{c14}. It contains an axis for every loxodromic
in \(E\), as the two endpoints of that element are in the limit set.

For a pair group the developed tree and this set are at Hausdorff distance at most
\(10^5\rho\). Indeed the orbit under \(H\) of \(x\) meets each long edge
at one endpoint. The \(H\)-orbit and the \(E\)-orbit are at bounded
Hausdorff distance. Given two distinct limit points, we may therefore
approximate them by endpoints of chords joining \(H\)-translates of \(x\).
The corresponding rows join representatives
within \(4\rho\) of these points. The estimates of Section~7.1 and properness show that a
limiting line stays within \(300\rho\) of the row images, allowing closure of the latter. All
other lines with those ends are within \(8D\).

Conversely, we extend a row beyond a given edge indefinitely both ways through long
edges. The estimates on the products at a middle vertex applied to every subchain give bounded
products for opposite rays and products tending to infinity for two points tending out along
one ray. The two rays therefore converge to distinct ideal points in the limit set. Chords
along the row limit subsequentially to a line within \(200\rho\) of the given edge. This
proves the claimed bound.

The action of \(E\) on \(Y_E\) is cocompact, since its orbit is coarsely dense and the space
is closed and proper. The same is true of the finite-index \(N\).

Bounded closed subsets are compact also for the intrinsic path metric.
Indeed, given an ambient convergent sequence in the thickening, properness
gives a subsequence along which shortest segments to the closed core
converge. Near the outer boundary we move a fixed, arbitrarily small
distance inward along these segments. The resulting points are then at
least this far from the complement, so nearby ones can be joined to their
limit by ambient geodesics inside the thickening. Letting the inward
distance tend to zero gives intrinsic convergence. Interior points require
no adjustment. For an axial group cocompactness follows directly by
\eqref{eq:4}.

\subsection{Identifying turns on a row}

We now show how the turns of a row determine the subgroup when two
cone bases have a long overlap. The errors in the comparison concern
distances in \(X\). The resulting subgroup containments are exact.

Suppose the \(5D\)-neighborhoods of two pair sets \(Y_E\) have intersection of diameter \(>
2000L\). We join two points of the intersection at distance \(> 2000L\) by a geodesic. There is a subsegment of
length \(1000L\), parametrized by a common distance coordinate, on which a row in each
developed tree can be read with its nominal length parameter, up to distance \(R\) in \(X\).
More explicitly, after translating and orienting the row parameter, the representative at each
parameter is at distance \(\le R\) from the corresponding point on this geodesic.

To bound the lengths of the rows it suffices to consider the central
\(1200L\) of the geodesic. Its endpoints lie within \(10D\) of both sets
\(Y_E\) by quasiconvexity and a thin quadrilateral whose short sides
join the original ends to points of the sets within \(5D\). In each
tree we approximate each new endpoint by a developed vertex within
\(\ell
+ 2 \cdot 10^5\rho\). Such a vertex in the subdivided tree of
long edges is obtained by Section~7.3 and passage to the end of a
constituent edge. Changing its representative at the beginning or end
of a row costs at most \(4\rho\).

The entire path between these vertices has fewer than \(10^5 \cdot 2^m\) elementary edges by
the lower distance estimate in Section~7.1. Its chord has endpoints within \(L\) of the ends
of the \(1200L\) segment. We orient the row accordingly. The part of this chord at distance at
least \(5L\) from both ends, and the corresponding part of the geodesic, fellow travel to
within \(8D\) by thin quadrilaterals.

To fix the origin of the parameter, we match the point of the original
\(1200L\) segment at distance \(20L\) from the first end with a point
of the chord within \(8D\), assigning them equal parameters. For a
point of the central \(1000L\) of the original segment, any match on
the chord within \(8D\) follows the first match, by comparison of distances from the initial
endpoints. Its coordinate after the shift is within \(16D\) of the prescribed one.

There is therefore a chord point at the prescribed coordinate, within \(24D\) of the given
point. The row parameter differs from its chord parameter in distance by at most the first
refinement in Section~7.1, far below \(R\). The \(100L\) margins keep all indicated
coordinates on both rows. This proves the common-coordinate assertion without a bound on the
original diameter.

In both rows a common coordinate now locates points that are close in \(X\), even though the
rows may have different spacings. The following properties refer to coordinates of a row, with
an origin \(o\) at any long vertex of the type \(X_a\). Either direction for the coordinate
can be used. For \(1 \le k \le m-1\) put \(h=d/2^k\).

\begin{enumerate}
\item The cells of length \(h\) with endpoints \(o+jh\) are translates of \(B_{m-k}\),
alternately forward and backward. Thus subintervals internal to cells repeat in the same
direction under a shift of \(2h\). The identification comes from a group element.

\item At a point \(o+jh\) with \(2^k\) not dividing \(j\), the oriented subpath of radius at
most \(h/2\) has one of two types, prescribed by the sign
\[
 \sigma(j)=
 \begin{cases}
  +1 & \text{if the odd part of }j\text{ is }1\pmod 4,\\
  -1 & \text{otherwise}.
 \end{cases}
\]
Any two such subpaths of the same radius are identified by a group element in the same
direction when their signs agree and in reverse directions when their signs differ. To see
this, within a forward long edge the turns are \(W_{k-1}\) with \(b\) standing for
\(W_{m-k}\). More explicitly, for \(r = m-k\), the successive cells in a forward long edge
have translate labels given by the prefixes of \(W_{k-1}(a,W_r)\) and alternate between the
two directions.

At a joint of initial ends the two half-legs, up to one translate, are \(B_{r-1}\) traversed
backwards and \(a^e B_{r-1}\), for sign \(e = \pm 1\). At a joint of terminal ends they are
\(W_{r-1} B_{r-1}\) traversed backwards and \(W_r^e W_{r-1} B_{r-1}\). Left multiplication by
\(W_{r-1}^{-1}\) takes these to the first form. The two forms for signs \(+1\) and \(-1\) are
reversals of one another up to translation by \(a^{-1}\).

For the sign rule, the word of turns of a folded block is the preceding word, a positive turn,
and the reversed word with signs negated. For instance at \(k = 3\) the seven signs inside a
forward edge are \(+,+,-,+,+,-,-\). The odd-part rule has exactly this recursion. Indeed
\(\sigma (2^k-j)=-\sigma (j)\) for \(0<j<2^{k-1}\). Reversing the long edge reverses and
negates the word, giving the rule also in the next block. The signs repeat with period
\(2^{k+1}\) on the indicated indices. These facts give the claim including negative
coordinates.

\item At any main vertex (a long-edge endpoint) a nonidentity element of its cyclic vertex
group carries the incoming arm of length \(d\) to the outgoing arm of length \(d\) in reverse
parameter order. Indeed the incident long edges form a free transitive set under that vertex
group. This element generates the vertex group, since its order is prime.
\end{enumerate}

These identifications are exact on open elementary edges of the developed paths. At their
endpoints a different choice of representative costs at most \(4\rho\). Thus in the common
geodesic coordinate each identification holds to within \(3R\) at every point of the relevant
intervals. If a composition of such identifications sends the two ends of an interval of
length \(\ell '\) to one another to within \(e\), then
\begin{equation}\label{eq:19}
 \ell' \le 3e + 4\rho.
\end{equation}
In fact the square of the composition moves an endpoint by at most \(2e\), so \eqref{eq:15}
gives the bound. Errors under a composition add since all the maps are isometries.

\subsection{Alignment and containment}

We first compare the spacings and then the origins of the two rows.
For example, substituting \(W_1(a,b)\) for \(b\) doubles the initial
bridge and gives
\[
 W_m(a,W_1(a,b))=W_{m+1}(a,b)=W_m(a,b)\,a\,W_m(a,b)^{-1}.
\]
Thus the new pair can generate a subgroup of the original pair group,
which is why we must allow containment. Let \(d_1,d_2\) be the two
nominal lengths. We may place the origins \(o_1,o_2\) within \(10L\)
of the midpoint of the common segment, both of type \(X_a\) in their
respective trees. We claim that every main vertex \(u\) of row \(2\)
at distance \(\ge 5L\) from the ends satisfies
\begin{equation}\label{eq:20}
 \dist(2(u-o_1),(d_1/64)\Z)\le 10^4 R.
\end{equation}
Indeed, let \(h=d_1/64\) and suppose the inequality fails. On one
side of \(u\), within distance \(d_2\), we can find two points of the
form \(o_1+jh\), \(o_1+(j+2)h\), \(j\) odd, with a margin of \(1000R\)
at either end of the arm. This is possible since \(d_2/h > 20\).
The intervals of radius \(1000R\) about these points have opposite
turn signs, since \(j\) is odd and the indices differ by \(2\).
The turn at \(u\) reflects both intervals into the other arm, reversing
the parameter.

Both reflected intervals are strictly internal to \(h\)-cells of row \(1\) by failure of
\eqref{eq:20}, and they differ by \(2h\). Hence they are identified in the same direction.
Composing the two uses of the turn, the cell identification and the opposite-sign
identification gives a reversal of an interval of length \(2000R\) with error \(\le 12R\).
This contradicts \eqref{eq:19}.

Applying \eqref{eq:20} to consecutive vertices and then interchanging
the two rows, we obtain positive integers \(i,j \le 500\) such that
\[
 |128 d_2 - i d_1| \le 2 \cdot 10^6 R,\qquad |128 d_1 - j d_2| \le 2 \cdot 10^6 R.
\]
Substitution gives \(|ij-128^2| d_1 \le 2 \cdot 10^9 R\). Thus \(ij = 128^2\), since the left
side otherwise exceeds the right side. In particular \(i\) and \(j\) are powers of two. We order
the lengths so that \(d_1 \le d_2\). Since \(0.99L \le d_1,d_2 \le 3.01L\), we have \(i=128\)
or \(256\). Write \(f=i/128\), so
\[
 |d_2-fd_1|\le 2\cdot 10^4 R,\qquad f\in\{1,2\}.
\]
It remains to compare the origins. We put \(n_1=128\), \(n_2=128f\), \(h_1=d_1/n_1\),
\(h_2=d_2/n_2\). From \eqref{eq:20}, \(|o_2-o_1-qh_1| \le 10^4 R\) for some integer \(q\) with
\(|q| \le 3000\). We compare the turn at index \(j\) of row \(2\) with that at \(j+q\) of row
\(1\) for \(1 \le j \le 2n_2\), ignoring multiples of the respective main spacings in grid
units. The two centers differ by \(< 10^7 R\), and all comparisons are far inside the common
segment. Since the radius \(h_1/4\) is smaller than both half-cell
lengths, we can compare the turns on intervals of this radius. There
is a single sign \(v\) for which
\begin{equation}\label{eq:21}
 \sigma(j)=v\,\sigma(j+q)\qquad
 \text{whenever }n_2\nmid j\text{ and }n_1\nmid (j+q).
\end{equation}
Indeed two different ratios would give a reversal by using the two turn identifications in
opposite trees. At each comparison the displacement between the two centers contributes at
most \(10^7 R\) to the error. The resulting error is \(< 10^8 R\), contradicting \eqref{eq:19}
at length \(h_1/2\).

We claim that \(128\) divides \(q\). The comparison extends
periodically to all valid integers, since \(2n_2\) is a common period on these indices. If
\(q\) is odd, choose odd \(j\) with \(j+q \equiv 2\) modulo \(4\), and compare \(j\) and
\(j+4\). The first signs stay the same and the second change. If \(q\) is twice an odd number,
choose \(j\) with \(j+q \equiv 4\) modulo \(8\) and compare \(j\) and \(j+8\). Again only the
second sign changes. Finally if the exact power of two dividing \(q\) is \(2^t\) with \(2 \le
t \le 6\), comparing odd \(j\) gives \(v\) positive. For \(j = 2^{t-1}\) the sign changes, a
contradiction. None of these tests uses an excluded index.

Consequently \(o_2\) and \(o_2+d_2\) match two main vertices of row \(1\) within \(10^5 R\).
At either matched vertex we compare the two generating turns of
item \(3\) in Section~7.4. We multiply the inverse of the turn in
the first row on the right by the turn in the second. This product
moves the endpoints of the incoming edge of row \(1\) by \(\le 10^8 R\). Indeed on the common portion of
the two incoming arms the two reflected parameters differ by twice the center error. At either
end one need only move in by the center error if a parameter is missing, since \(d_2 \ge
d_1\). The cost of returning doubles this extra error, and passing between representatives and
the geodesic adds at most \(10R\). Thus the product belongs to \(K_1\) by the endpoint test.

Each turn of row \(2\) at these vertices is therefore in \(H_1K_1\). The two turns generate
\(H_2\), which is consequently contained in \(E_1\). All of \(K_2\) moves the same two
endpoints by \(< 10^8 R\), by the uniform bound on its own tree and proximity of the common
segment. This gives \(E_2 \le E_1\). If \(f=1\), the reverse comparison costs an additional
arm-length discrepancy at most \(2 \cdot 10^4 R\), so the same test gives equality.

We have proved the following criterion.
\begin{proposition}[Overlap and containment]
If \(E_1,E_2\) are pair candidates and
\[
 \diam(N_{5D}(Y_{E_1})\cap N_{5D}(Y_{E_2}))>2000L,
\]
then \(E_1\le E_2\) or \(E_2\le E_1\). In the strict case the infimum of loxodromic stable
lengths of the smaller subgroup is more than \(3/2\) times that of the containing one, by
\eqref{eq:18}.
\end{proposition}

A final application concerns an axis \(I\) of a translation of stable length \(\le T\). The
intersection of its \(20000D\)-neighborhood with the \(5D\)-neighborhood of a pair set has
diameter \(\le 2000L\). Otherwise the geodesic between far points in the intersection stays
within \(8D\) of \(I\) away from its two short end connections. Applying the common-coordinate
argument of Section~7.4 to the pair tree supplies a whole long edge with endpoints within
\(2R\) of \(I\). Its endpoints are moved by \(\le 4R+T+200D < M\) by \eqref{eq:4}. The
endpoint test puts this translation in a finite subgroup, a contradiction.

\section{The induction step and the infinite sequence}

The initial action is that of the free group of rank two on its tree
with edge lengths \(2T\). The hyperbolicity and length bounds hold,
\eqref{eq:11} follows from the exact tree formula, and torsion is trivial.
The same formula on the common axis gives \eqref{eq:13}. For \eqref{eq:10}
no nonidentity element moves even one point by at most \(b_0\), since
\(2T>b_0\). We also fix a point moved by at most \(2T\) by both generators.
The maps to the subsequent spaces are \(\varepsilon\)-Lipschitz, so the
same bound holds at its successive images.

\subsection{The family of subgroups}

We consider all conjugates of the pair candidates arising from \eqref{eq:17}.
There are only finitely many conjugacy classes of candidates. Indeed,
properness and cocompactness give only finitely many pairs of bounded
energy up to conjugacy. For a fixed pair the subgroup \(H\) is determined,
and the kernel \(K\) is a finite subgroup normalized by \(H\). Two such finite extensions for the same \(H\)
have intersecting hulls of infinite diameter since they have the same limit set. They have the
same infimum of loxodromic stable lengths by passing to \(H\). The overlap conclusion forces
equality. This argument removes any ambiguity from the initial choices of representatives,
including the choices of \(x,y\).

If two candidates are nested, the hulls have infinite intersection diameter by inclusion of
their limit sets. By Section~7.5 every candidate is contained in a maximal one, since each
strict enlargement reduces the positive infimum in \eqref{eq:18} by a factor \(> 3/2\), and
those infima are all \(> L\). We therefore retain precisely the
inclusion-maximal candidates. Distinct members of this family have
overlap at most \(2000L\).

For each retained \(E\) the full stabilizer of \(Y_E\) is \(E\).
Indeed, if \(gY_E = Y_E\), the conjugated candidate equals \(E\)
by the same comparison. Thus \(g\) normalizes \(E\). To deduce membership
in \(E\) we must also distinguish the two types of long-edge endpoints.

We apply the common-row argument to the original tree and its translate
by \(g\), with identical nominal lengths. By Section~7.5 the coordinates
of matched main vertices differ by at most \(10^5 R\). In this case
the phase is in fact a multiple of
\(256\) in units \(d/128\), with the positive relative sign. To see this, in \eqref{eq:21} odd
indices force \(v\) positive since \(128\) divides \(q\). If \(q\) were \(128\) modulo \(256\)
the index \(64\) would give a negative ratio.

Thus an entire directed long edge in the translated tree matches a directed long edge of the
original tree with corresponding endpoint types. There are \(h_1,h_2\) in \(H\) for which the
endpoints of \(h_1B_m\) and \(gh_2B_m\) in \(X\) are within \(10^6R\) in their given order.
The endpoint test gives \(h_1^{-1}gh_2\) in \(K\). Thus \(g\) belongs to \(E\). This also
proves that different retained groups have different \(Y_E\).

For each retained orbit we choose one pair map as in Section~3.3 and
extend the choice of kernel by conjugation. Normality in \(E\) makes
this choice equivariant. Finitely many orbits suffice, even when many
original pairs give the same maximal group.

We complete the family by adjoining the maximal elementary groups \(E\)
of all loxodromics of stable length \(\le T\). By \eqref{eq:4} and
proper cocompactness there are only finitely many conjugacy classes of
these groups. The two ends determine the hull stabilizer, which is
exactly \(E\). A translation \(t\) generating the quotient by the
finite kernel has stable length \(\le T\), since the stable length of
any loxodromic in \(E\) is a positive integer multiple of \(\tau (t)\).
The axial kernels of Section~3.3 again extend by conjugation.

For two distinct such groups, two translating generators move the intersection of the enlarged
hulls by at most \(2T+10^6D\) by \eqref{eq:4}. Since the generators give a non-elementary
subgroup, the overlap diameter is \(\le B(2T+10^6D)\). Mixed overlaps have already been dealt
with in Section~7.5.

None of these groups \(E\) is the whole \(G\). This is clear for the elementary groups. If a
pair group were \(G\), projection to \(C_p \ast C_p\) would yield a loxodromic element from
one of the two fixed generators or from their product, by the free product tree. It would move
the retained point by at most \(4T\), contradicting \eqref{eq:18}. In particular if the family
is nonempty there are at least two different cones upstairs, since a set \(Y_E\) stabilized by
the whole group would have \(E = G\).

\subsection{Bounds for the relations}

On \(Z = \varepsilon X\) we have \(\varepsilon D \le 10^{-1000}\) and overlap \(\le 2000\eta <
10^{-1000}\). In an axial group the primitive translation has stable length at least \(j_0\)
in \(X\). Any loxodromic mapping into \(K\) has stable length at least \(\varepsilon p j_0\)
in \(Z\), greater than \(10\pi \sinh \rho\). A loxodromic of a pair group mapping into a port
has projection to \(H\) of cyclically reduced syllable length greater than \(c\) by the cyclic
coefficient test of Section~3.1. Hence its stable length in \(Z\) is at least
\[
 \varepsilon c (0.99L-R) > 10\pi \sinh \rho.
\]
In particular the nontrivial elements of every filling kernel have these length bounds since
finite subgroups inject into the local quotients. Each \(N\) acts cocompactly by Section~7.3
and its axial counterpart. Finally every loxodromic of stable length \(\le T\) is in one of
the axial groups and has finite-order image. This verifies the hypotheses
of Section~6.

We can therefore form the simultaneous quotient, or simply rescale if
the family is empty. By Section~6 the new action is geometric and satisfies
the same assertions on marked finite subgroups and the same metric bounds.
Thus Sections~4 and \(5\) apply again. Induction gives an infinite sequence
\(G_0 \to G_1 \to G_2 \to \ldots\) with a non-elementary action at every
stage.

Passing to maximal candidates loses none of the required relations.
For every pair \(a,b\) in \eqref{eq:17}, maximal or otherwise,
the images of \(a\) and \(W_m(a,b)\) lie in the same finite group
of class at most \(c\) \emph{one step later}. Hence
\begin{equation}\label{eq:22}
 W_{m+c}(a,b)=a\qquad\text{in the next group}.
\end{equation}
Only membership in the containing maximal group is used here. No agreement of chosen quotient
maps for nested pairs is necessary.

\subsection{Killing the abelianization at the first step}\label{sec:perfect}

The ordinary first step would merely rescale the free tree. We use
this step to impose two relations independent of \(p\). They will
give a simple quotient of the whole group and, later, a perfect
torsion-free example. Here the kernels are the full cyclic stabilizers,
so the first hypothesis of Proposition~\ref{prop:passage} does not
apply. We verify the induction hypotheses directly.

We put \(b=2^m V^2\), and for free generators \(u,v\) set
\[
 r(u,v)=u\prod_{j=1}^{b}
 \bigl(u v^{4j-3}u^{-1}v^{-(4j-2)}
       u v^{-(4j-1)}u^{-1}v^{4j}\bigr).
\]
Our two relators are \(r(z_1,z_2)\) and \(r(z_2,z_1)\), with exponent-sum
vectors \((1,0)\) and \((0,1)\). Both are cyclically reduced and neither
is a proper power. Thus in the free action on the tree the stabilizer
of each axis is generated by the corresponding word. Indeed it acts
freely by translations and a shorter generator would give a proper power.

In the periodic label of the first axis, the maximal \(z_2\)-runs
have distinct absolute lengths \(1,\ldots,4b\) in a period, and the
\(z_1\)-runs have length at most two. Every path of \(20b\) edges on
this axis contains a complete \(z_2\)-run of length at least three
with a \(z_1^{\pm1}\) edge on either side. Indeed after a possible
partial run, at most two short runs precede such a run. Its signed
length identifies both its position modulo the period and the direction
of traversal. It cannot occur on the second axis. Since labels determine
paths from a given vertex, two distinct translates of these axes,
allowing either word, share fewer than \(20b\) edges.

In \(Z=\varepsilon X\) the axes themselves serve as pieces and their
full stabilizers as filling kernels. The pieces are convex and form
two orbits, and the kernels act cocompactly. In a tree the intersection of the
\(5\delta\)-neighborhoods of two lines has diameter at most the length
of their common segment (zero for disjoint lines) plus \(10\delta\).
Indeed trimming \(5\delta\) at each end of a segment in the intersection
leaves a segment on both lines. For \(\delta=\varepsilon D\) we have
\[
 40T\varepsilon b+10\delta<\eta,\qquad
 2T\varepsilon b^2>10\pi\sinh\rho .
\]
Here \(2^m>T\), \(\varepsilon b=\eta/(10^{120}2^m)\) and
\(\varepsilon b^2=\eta V^2/10^{120}\), with \(V>c\) and
\(\eta c=10^8F_\rho\). Each period has more than \(b^2\) edges,
so the second inequality bounds the displacement of every nontrivial
kernel element from below.

Theorem~\ref{thm:cone} therefore applies. All apex stabilizers downstairs
are trivial. By the center and exterior lift argument of Section~6.1
every finite subgroup is trivial as well. The quotient is perfect by
the exponent sums, and nontrivial since either generator moves a base
vertex upstairs by at most \(2T\varepsilon<\rho/5\), below the kernel
displacement bound there. A nontrivial torsion-free perfect group
cannot be elementary.

The apices still enter the metric estimates, but the history of
Section~3.2 records only the trivial subgroup. The arguments for \eqref{eq:10}, the stable-length bound
and \eqref{eq:11} in Section~6.2 use only the small lifts, the base
estimates and the absence of surviving translations of old length
\(\le T\), which is automatic in the starting tree. Equations
\eqref{eq:12}--\eqref{eq:13} follow from trivial torsion and the
loxodromic case of Section~6.2. The proof of the string lifting lemma
in Section~6.1 applies verbatim on the exterior paths, and its finite
case is trivial. There are no pairs in \eqref{eq:17} at stage
zero, so \eqref{eq:22} holds vacuously. The retained generator
displacements only decrease. All subsequent steps are those of
Sections~8.1--8.2. We use this choice of first step from now on.

\section{Reversals of translation axes}

We turn to the Engel orbit in the actions just constructed. If two
translation axes follow one another for a long interval, conjugation
can shorten that interval or reverse its orientation. To bound successive
reversals we need to recognize the rotations responsible for them.
Here it matters that the constants \(D,W\) in \eqref{eq:13} are
independent of the cone radius, since the translation length may be
comparable to or smaller than \(\rho\).

Suppose an element exchanges the ends of a segment of length \(\ell\)
with error \(\le e\) at both ends and \(\ell > 10W+3e\).
Its square moves either end by \(\le 2e\) whereas its own displacement there is at least
\(\ell -e\). Thus \eqref{eq:13} is impossible. By \eqref{eq:14} it is a new element fixing an
apex \(v\) at distance \(\le \rho +e+W\) from both ends. All points of the segment are then
within \(\rho +e+W+2D\) of \(v\), by the four-point inequality.

Two such exchanges on overlapping subsegments of the same line have
the same apex as soon as their intersection has length \(> 2(e+W)+10D\).
Indeed, for common points \(x,y\) and distinct apices \(v,v'\) we would have
\[
 2\rho +d(x,y) \le d(v,v')+d(x,y) \le 2(\rho +e+W+2D)+2D.
\]
\subsection{Projection intervals for two lines}

Let \(I = \gamma\) be an axis of \(a\) and \(J = \beta\) an axis
of \(h\), both oriented in the directions of translation. Suppose \(h\)
is conjugate to \(a\), the group \(\langle a,h\rangle\) is non-elementary
and the common stable length \(t\) is \(\ge s/100\). We compare the pair
\(I\), \(J\) with the pair \(I\), \(hI\), since \(hI\) with the orientation
of \(h\gamma\) is an axis for \(hah^{-1}\).

For two lines with no shared ideal end let \(P_I(J)\) be the closed interval spanned in the
\(\gamma\)-coordinate by all projections of points of \(J\). It is bounded, since an unbounded
projection would give asymptotic rays.

More precisely, every point of the projection interval at distance
greater than \(100D\) from both ends has distance \(\le 8D\) from the
other line. Indeed we can find points projecting beyond it on both sides
and form a quadrilateral with the two projection segments. Each point
of a projection segment still has the same foot as a closest point.
By \eqref{eq:3} the given point cannot lie within \(8D\) of either
segment, proving the assertion. An unbounded interval would therefore
give a common ideal end. We write
\[
 \begin{gathered}
 q=|P_I(J)|,\qquad [\ell,r]=P_J(I),\qquad p'=r-\ell,\qquad q'=|P_I(hI)|,\\
 g=d(I,J),\qquad g'=d(I,hI),\qquad H_0=10^8D.
\end{gathered}
\]
Here \(|P|\) denotes the length of an interval \(P\).
In Section~9 \(H_0\) denotes an error bound, independently of the
lifted elements in Section~6. We use \(q'\) only when the next pair
is also non-elementary. Applying the preceding observation in both
directions gives \(|p'-q| \le 1000D\), since projecting two points
of the central interval onto the other line decreases their distance
by at most \(16D\). If \(g > 10D\) then both spans are \(\le 200D\).

Two further consequences of \eqref{eq:3} will be useful. If three points in order on a
geodesic project to a line, the middle projection is within \(100D\) of the interval between
the outer projections. Also if it is farther than \(100D\) from both outer projections the
middle point is within \(100D\) of the line. In fact when both projected steps exceed \(100D\)
we apply \eqref{eq:3} to each step and compare the sum with the path between the outside points
via their projections. This bounds both twice the distance of the middle point to the line and
the excess of the two projected lengths over the distance between the outer projections by
\(40D\). Smaller projected steps require only the first assertion.

In particular, a point whose projection lies more than \(100D\) from
both ends of the projected interval lies within \(100D\) of the line.
Indeed, for points projecting sufficiently near the two extremes, our
point lies between them on the projecting geodesic. Otherwise one of
the extreme points would lie in the middle, contradicting the first
assertion. The second assertion now applies.

When \(q > 10000D\) the projection intervals on the two lines match, in the same or opposite
direction, to within \(10000D\). More precisely there is a sign \(\sigma\) and an endpoint
\(v\) of \(P_I(J)\), its right endpoint if \(\sigma = 1\) and its left endpoint if \(\sigma =
-1\), such that
\begin{equation}\label{eq:23}
 d(\gamma(v-\sigma u),\beta(r-u))\le 10000D
    \qquad(0\le u\le p').
\end{equation}
Indeed the points \(\beta (\ell),\beta (r)\) are within \(120D\) of \(I\) by the
central-interval observation. Their projections are in \(P_I(J)\) and are at distance \(\ge
p'-240D\), so they are within \(1240D\) of its two endpoints, in one of the two orders.
Comparison of the two geodesics starting at the \(r\) end, using the
segment lengths and a thin quadrilateral, gives \eqref{eq:23}. Thus
the sign records the relative orientation.

\subsection{The change of projection interval under conjugation}

By \eqref{eq:4} and the projection estimate following it, the projections
of \(hI\) onto \(J\) agree with those of \(I\) shifted by \(t\), up to
\(500D\). Thus on \(J\) we compare \([\ell,r]\) with an interval close to
\([\ell +t,r+t]\). A sufficiently large gap separates the axes, while a substantial
overlap forces \(I\) and \(hI\) to follow their common part. The delicate
case occurs when the intervals nearly meet at an endpoint. The outgoing
rays may then continue together well beyond the projection intervals.

The distance from \(hI\) to \(J\) differs from \(g\) by at most \(8D\), since \(hJ\) and \(J\)
have the same ends. In particular, if \(q < t-H_0\) then
\begin{equation}\label{eq:24}
 g' \ge 2g + t-q-H_0/2.
\end{equation}
Indeed the two projection intervals have gap \(\ge t-p'-500D\). We apply \eqref{eq:3} to any
points of \(I\) and \(hI\). Once \(g\) exceeds \(10D\), subsequent spans are small and
\eqref{eq:24} gives growth at least \(2g+t/2\) in the next distance.

If \(q > t+H_0\) then
\begin{equation}\label{eq:25}
 |q'-(q-t)| \le H_0/2.
\end{equation}
For the lower bound the central part of \([\ell +t,r]\), trimmed by \(2000D\) at both ends,
lies within \(8D\) of both lines \(I,hI\). Its ends can be compared in \(P_I(hI)\) by
projecting nearby points of \(hI\) to \(I\). This costs less than \(200D\) besides the
trimming.

For the upper bound we consider points of \(I\) in the central part of \(P_I(hI)\) obtained by
trimming \(100D\) at each end, if nonempty. For each there is a point of \(hI\) within \(8D\). Their
projections to \(J\) are within \(40D\) of each other and in \([\ell +t-1000D,r+1000D]\).

Each such point of \(I\) is within \(200D\) of \(J\). In fact its projection is far from the
left end of \([\ell,r]\). If it is \(>100D\) from the right end as well,
we apply the three-point consequence of \eqref{eq:3} with points of \(I\)
projecting near the extremes. Otherwise the nearby point of \(hI\) has
projection far from the right end of \(P_J(hI)\) and also far from the
left end since \(p'-t > H_0-1000D\). The same argument then applies to
that point. Consequently the central
interval has length at most \(p'-t+2000D+400D\) by comparing on \(J\). Adding the two trimmed
parts proves the upper bound.

It remains to analyze the near equality
\begin{equation}\label{eq:26}
 |q-t| \le H_0.
\end{equation}
Suppose also that \(q' \ge t-H_0\). We claim that the next sign is negative and
\begin{equation}\label{eq:27}
 d(h\gamma(v-\sigma t-\sigma u),\gamma(v+\sigma u))\le 100H_0
    \qquad(0\le u\le q').
\end{equation}
When \(\sigma = -1\) the next left endpoint of \(P_I(hI)\) is within \(10H_0\) of \(v-q'\).

The case of a tree with \(p' = t\) illustrates \eqref{eq:27}. The intervals on \(J\) meet at \(r = \ell +t\).
The incoming portion of \(I\) ends at
\(\beta (r)\), whereas \(h\) sends the start of that portion, at \(\beta (\ell)\), to \(\beta
(r)\). To extend a common path beyond this point, the part of \(I\) after the \(r\) end and
the translate of the part before the \(\ell\) end must coincide. Their parameters run in
opposite directions. We need both the sign and the location of this common path to bounded
error.

Returning to the hyperbolic space, we deduce from \eqref{eq:23},
\eqref{eq:4} and \(|p'-t| \le H_0+1000D\) that
\[
 d(h\gamma (v-\sigma t),\gamma (v)) \le 3H_0.
\]
Indeed the path via \(h\gamma (v-\sigma p')\), \(h\beta (\ell)\),
\(\beta (\ell +t)\) and \(\beta (r)\) has length at most \(2|p'-t|+20200D\).

Let \(x=\gamma (i)\) lie in the interval \(P_I(hI)\) trimmed by \(100D\)
at each end, and let \(hy=h\gamma
(j)\) lie within \(8D\) of \(x\).
Comparing projections to \(J\), we see that the projection of \(x\)
is within \(2H_0\) of \(r\) and that of \(y\) is within \(2H_0\) of
\(\ell\). Indeed the interval \([\ell,r]\) and its translate by \(t\)
overlap or are separated by at most \(H_0+1000D\) at these endpoints,
and the individual projection errors are at most \(500D\) and \(40D\).
We deduce
\[
 u_1 = \sigma (i-v) \ge -4H_0,\qquad u_2 = \sigma (j-(v-\sigma t)) \le 6H_0.
\]
For the first inequality suppose \(u_1 < -4H_0\). The point \(\gamma (v-4\sigma H_0)\) between
\(x\) and \(\gamma (v)\) projects by \eqref{eq:23} to within \(30000D\) of \(r-4H_0\). Both
outside points project within \(2H_0\) of \(r\), a contradiction to the three-point
observation. For the second suppose \(u_2 > 6H_0\). Now \(\gamma (v-\sigma t+6\sigma H_0)\) is
between \(y\) and \(\gamma (v-\sigma p')\). Its projection is within \(30000D\) of
\(r-t+6H_0\) by \eqref{eq:23}, hence more than \(4H_0\) from \(\ell\). Both outside points
project within \(2H_0\) of \(\ell\). This is again impossible.

Comparing distances to \(\gamma (v)\) and \(h\gamma (v-\sigma t)\) gives
\(\bigl||u_1|-|u_2|\bigr| \le 4H_0\). Hence \(|u_1+u_2| \le 16H_0\), using the two one-sided
bounds when the signs agree. This proves \eqref{eq:27} with error \(\le 20H_0\) at the
indicated values \(u_1\). The interval of signed coordinates \(\sigma (i-v)\) before trimming
has length \(q'\) and left endpoint between \(-5H_0\) and \(5H_0\). The lower bound follows
from the trimmed interval. For the upper bound, project \(h\gamma (v-\sigma t)\) onto \(I\).
Its projection is within \(3H_0+30D\) of \(\gamma (v)\) by \eqref{eq:3}. Every \(u\) in
\([0,q']\) is thus within \(6H_0\) of a trimmed parameter \(u_1\). Extending by unit speed on
the two lines proves \eqref{eq:27}. For \(\sigma = -1\) the left end in the original
coordinate of \(P_I(hI)\) is \(v-q'\) up to \(5H_0\).

To determine the next sign we compare \eqref{eq:27} at \(u = q'/4\) and \(3q'/4\) with \eqref{eq:23}
for the two new lines \(I\) and \(hI\). Both corresponding points on \(I\) are at least
\(q'/5\) inside \(P_I(hI)\) and the two projection lengths agree to \(1000D\). If the new sign
were positive, their matching parameters on \(h\gamma\) in \eqref{eq:23} would differ by
\(\sigma q'/2\) in that order. In \eqref{eq:27} those parameters differ by \(-\sigma q'/2\).
Each individual parameter comparison costs at most \(100H_0+10000D\), impossible since \(q'
\ge t-H_0\). Thus the next sign is negative.

\subsection{Bounding successive reversals}

A reversal cannot restore an arbitrarily long overlap. In fact, under
\eqref{eq:26} we cannot have \(q' \ge 2t-4H_0\). Otherwise \eqref{eq:27}
and \eqref{eq:4} imply that for \(k = 1,2\) the isometry
\[
 a^{-k\sigma} h a^{-\sigma}
\]
exchanges \(\gamma (v)\) with \(\gamma (v-k\sigma t)\) to within \(200H_0\). For \(k = 2\) one
can extend \eqref{eq:27} by up to \(4H_0\) at cost at most \(8H_0\). By Section~9 the two
isometries belong to the same finite apex group, since the intervals overlap in length \(t\).
Their ratio \(a^{-\sigma}\) is loxodromic, a contradiction.

We now consider a run of successive indices in \eqref{eq:26}, using axes \(J_{i+1} = h_i I\) with
\(h_{i+1} = h_i a h_i^{-1}\). After the first transition every sign in the run is negative.
For consecutive negative signs the corresponding parameters satisfy
\[
 |v_{i+1} - (v_i-t)| \le 12H_0.
\]
If the run contains ten indices, we renumber them starting with the second as \(0\). For \(i =
0,\ldots,7\) the isometry \(a h_i a\) exchanges the points with parameters \(v_i\) and
\(v_i+t\) to within \(200H_0\) by \eqref{eq:27} and \eqref{eq:4}, extending by at most \(H_0\)
in the parameter when needed. Conjugating by \(a^i\) gives eight elements
\[
 s_i = a^{i+1} h_i a^{1-i}
\]
exchanging the same pair \(\gamma (v_0),\gamma (v_0+t)\) to within \(1000H_0\). Indeed
\(|v_i+i t-v_0| \le 84H_0\) and \eqref{eq:4} costs at most \(200D\) for each use of \(a^i\).
Since \(t \ge s/100\), \eqref{eq:13}--\eqref{eq:14} and Section~9 put all eight in the same
apex stabilizer as new elements. Section~4.4 rules this out. Thus every run has fewer than ten
indices.

\section{A uniform exit bound}

We can now bound the length of a string \(h_{i+1} = h_i a h_i^{-1}\)
with \(h_0\) conjugate to \(a\), as long as the pairs remain
non-elementary and their energies stay bounded. We write
\(\lambda_i = \lambda
(a,h_i)\).

\begin{proposition}[Exit bound]\label{prop:exit}
Suppose that all the pairs in the string are non-elementary and that
\(\lambda_i\le U_0\) throughout. Put \(t=\tau(a)\).
If \(t\ge s/100\), the string has fewer than \(R_0\) indices.
If \(0<t<s/100\), it has fewer than \(3R_0\) indices.
\end{proposition}
\begin{proof}
For \(t = \tau (a) \ge s/100\) we first bound the number of steps with
overlapping projections. Once the gap is sufficiently large it grows
geometrically. Thus the bound \(\lambda_i \le U_0\) will give fewer
than \(R_0\) indices, with only logarithmic dependence on \(U_0\).
The initial span \(q\) is at most \(B(10t)+1000D\). Indeed, on the
central interval of Section~9.1 both translations move points by
\(\le 10t\) by \eqref{eq:4}, so Section~5.3 applies. Moreover
\[
 \frac{B(10t)+1000D}{t}
 \le \frac{10^6(c+10)C_0}{s/100}+1100(c+12)+1
 < \tfrac14 cC_0.
\]
Here \(t\ge s/100\ge b_0\), \(s/100\ge10^{25}\) and \(C_0>10^6\).
Thus the number of steps needed to reduce the span is at most linear in \(c\) for fixed
\(D\). All gaps \(g\) are at most \(U_0+2W+2D<2^{10c}\) by
\eqref{eq:11}, the energy bound and Section~2.3.

As long as \(q>t+H_0\) it decreases by at least \(t/2\) by \eqref{eq:25}. Upon entering
\eqref{eq:26} the run is bounded by Section~9.3. An exit from the run to a value greater than
\(t+H_0\) gives a value \(< 2t-4H_0\), hence by \eqref{eq:25} the following value is \(<
t-H_0\). A value below \(t-H_0\) gives \(g' > H_0/2\) by \eqref{eq:24}. Thereafter
\eqref{eq:24} more than doubles the gap per step, since \(g > 10D\) makes \(q \le 200D\). Thus
the string has at most
\[
 30 + 2(B(10t)+1000D)/t + 10c < R_0 = cC_0
\]
indices. No comparison involves a length bound on the word for \(h_0\).

We shall also use the following count. A string of energies \(\ge s\) increasing by a factor
\(\ge 3/2\) per step has fewer than \(20c\) indices with energy \(\le U_0\). Indeed every two
steps more than double the value and \(U_0 < 2^{9c}\).

If \(0 < t < s/100\), a string with all \(\lambda_i \le U_0\) has fewer than \(3R_0\) indices.
First, a string with \(\lambda_i \le s\) cannot have \(R_0+2\) indices. There are no such
short translations in the starting tree. At any later stage we use \eqref{eq:16} to lift the
string one step. The lift of \(a\) must be loxodromic with stable length \(> T\), since its
image is loxodromic. Starting with the lifted \(h_1\) we have conjugate elements, so the
large-translation bound at the start of this section applies. All lifted pairs under
consideration generate non-elementary groups, since their images do. This is a contradiction.
Once \(\lambda_i > s\), inequality \eqref{eq:9} increases it by a factor at least \(3/2\)
while it stays in the string. By the second count there are fewer than \(20c < R_0\) more
indices with \(\lambda_i \le U_0\).
\end{proof}

For \(t=0\) we will use only the last growth argument when \(\lambda_0 \ge s\). In all these
assertions if a pair becomes elementary, Section~3.3 gives \(h_{i+c} = a\) from that index
\(i\). No assumption about the actual conjugator of the first pair is needed once the
recurrence begins.

\section{One Engel index at every stage}

\begin{proposition}[Uniform index for short torsion pairs]
At every stage \(i\), for torsion \(a\) and a conjugate \(h_0\) with \(\lambda (a,h_0) \le s\)
in \(G_i\), we have
\begin{equation}\label{eq:28}
 h_{n-1}=a\text{ in }G_{i+1},\qquad h_{j+1}=h_j a h_j^{-1}.
\end{equation}
\end{proposition}
\begin{proof}
Since the starting group is torsion-free, the assertion holds there.
Suppose inductively that it holds at the preceding stage.
Once equality holds it persists, since \(a\) is a fixed point of the
recurrence.

We consider the indices \(0\) through \(3R_0\) in \(G_i\). If a pair
is elementary, Section~3.3 gives the conclusion.
If an energy exceeds \(s\), its first such value is at most \(3s\), since a three-letter
product increases pair energy by at most a factor of three. Here \(3s < \ell_0\). From then on
\eqref{eq:9} applies up to the first value at least \(\ell_0\). This value is at most
\(3\ell_0\). It is reached in fewer than \(R_0\) further steps by the second count in
Section~10, since \(\ell_0 < U_0\). At that point \eqref{eq:22} applies
to the pair. Altogether at most \(4R_0 + m+c\) iterations suffice,
fewer than \(n-1\).

It remains to treat the case in which every pair in the string is
non-elementary and has energy \(\le s\). By \eqref{eq:16} the string
lifts to \(G_{i-1}\), with letters \(A_1\) and \(H_j\) and energies at
most \(U_0\). If \(A_1\) were loxodromic, Section~10 applied starting at
\(H_1\) would give fewer than \(3R_0\) indices, whereas \(H_1,\ldots,H_{3R_0}\)
give exactly that many. Thus \(A_1\) is torsion. Since \(h_0\) is
conjugate to \(a\), the marked lifting assertion gives that \(H_0\) is conjugate to \(A_1\).
If the initial lifted energy were \(\ge s\), \eqref{eq:9} would again contradict the length of
this string. Thus \(\lambda_X(A_1,H_0) < s\) and we have precisely the initial hypothesis of
\eqref{eq:28} one stage earlier.

By induction \(H_{n-1} = A_1\) in \(G_i\), and projection gives
\eqref{eq:28}. Although we lifted only a prefix, the starting letters
determine the entire recurrence. Thus when a short pair lifts to a
short pair, the induction requires \emph{no additional iteration}.
\end{proof}

\begin{proof}[Proof of the infinitude and conjugacy assertions of Theorem~\ref{thm:main}]
Let \(G_{\infty}\) be the direct limit of the sequence, that is, the
quotient of the initial free group by the union of the increasing
normal kernels. The displacement of each fixed word at the successive
images of the initial basepoint
tends to zero, since the maps contract by \(\varepsilon\). Hence every
element eventually has finite order by the axial fillings (or by the
lower bound \(j_0\)), and \(G_{\infty}\) has exponent dividing \(p\).
For fixed words \(a,b\) let \(h_0 = b a b^{-1}\). At some stage \(a\)
is torsion and the energy of \(a,h_0\) is \(\le s\). By \eqref{eq:28}
we have \(W_n(a,b) = a\) in \(G_{\infty}\). The identity of Section~1 gives
\(e_n(x,y) = 1\) for all \(x,y\).

If \(G_{\infty}\) were finite it would be finitely presented on the
fixed generators. Finitely many normal generators for the limiting kernel would occur together
at a finite stage, making that stage finite, contrary to non-elementarity. Thus \(G_{\infty}\)
is an infinite quotient of the explicitly presented group \(B(n,p)\) of Section~1. Section~2.3
gives \(n < n_{\star}\) and \(P < 2^{n_{\star}}\). For every prime \(p > 2^{n_{\star}}\) we
therefore have a surjection \(B(n_{\star},p) \to B(n,p)\) onto an infinite group. This proves
the infinitude assertion. Since the group is nontrivial and every element has order dividing
\(p\), its exponent is exactly \(p\).

The stages at which new elements first appear distinguish infinitely
many conjugacy classes. Indeed, infinitely many fillings after the
first step must be nonempty. Otherwise a non-elementary group with a
geometric action would remain unchanged at all subsequent steps. Such a group contains
a loxodromic element (Section~2.6 of Coulon, as cited in Section~2.1). Pure rescaling would
bring its stable length below \(T\), forcing a filling.

At each such filling we choose a new element as in Section~6.3. Its order remains \(p\) by
the finite-subgroup embeddings. At the step where the later of two chosen elements appears,
the earlier one is old and the later one is new, so they cannot be conjugate. If they became
conjugate in the limit, a conjugating word would witness the equality already at some finite
stage. The marked lifting property in Section~3.2 would then give conjugacy back at the stage
where the later one appeared. This is impossible. In particular \(G_{\infty}\), and hence each
\(B(k,p)\) with \(k \ge n\) mapping onto it, has infinitely many conjugacy classes of elements
of order \(p\).
\end{proof}

\subsection{A simple quotient}

Traustason \cite[Theorem~4.1]{traustason} obtains a finitely generated
nonabelian simple section from any finitely generated non-nilpotent
\(k\)-Engel group. The two relations of Section~\ref{sec:perfect} allow
us to keep the original generating pair.

\begin{corollary}\label{cor:section}
For every \(k\ge n\) and every prime \(p>P\), the group \(B(k,p)\)
has an infinite two-generator nonabelian simple quotient of exponent
\(p\) satisfying the \(k\)-Engel law. The finite residual of \(B(k,p)\)
has finite index and maps onto the same simple group.
\end{corollary}
\begin{proof}
The quotient \(G_\infty\) of \(B(k,p)\) is perfect since it satisfies
both initial relations on its generators. Since it is finitely generated,
the union of any chain of proper normal subgroups is proper. Hence a
maximal proper normal subgroup exists. Let \(S\) be the corresponding
simple quotient.
It is perfect and nontrivial, hence nonabelian. It is infinite since
every finite group of exponent dividing \(p\) is a \(p\)-group and a
nontrivial finite \(p\)-group has nontrivial abelianization.
The two laws pass to \(S\), and its two marked generators suffice.

Let \(R\) be the intersection of the kernels of all finite quotients of
\(B(k,p)\). The finitely generated residually finite \(k\)-Engel group
\(B(k,p)/R\) is nilpotent by Wilson's theorem and hence finite by
its exponent. Thus \(R\) is finitely generated. Its image in
\(G_\infty\) is normal of finite index, hence all of \(G_\infty\)
since a perfect group of exponent \(p\) has no nontrivial finite
quotient. In particular \(R\) maps onto \(S\). Also \(R\) has no
proper finite-index subgroup, since the core of any such subgroup
in \(B(k,p)\) would contain \(R\).
\end{proof}

Two elementary consequences of the law describe the simple quotient
\(S\) more closely. First, the \(p-1\) nonidentity powers of any
\(x\ne1\) are pairwise nonconjugate. Indeed \(x^g=x^a\) implies
\(1=e_k(x,g)=x^{(a-1)^k}\), so \(a=1\bmod p\).

Second, every finite subgroup \(F\le S\) lies in a subgroup
\(F\times\bigoplus_{j\ge1} C_p\) with the given first factor.
Indeed, if \(g\) normalizes an infinite subgroup \(H\), every nonempty
fiber of the map \(h\mapsto[h,g]\) on \(H\) has cardinality
\(|C_H(g)|\). Its \(k\)-th iterate is constant, so \(C_H(g)\) is
infinite. There is a series from \(1\) to \(F\) with successive terms
normal in the next and cyclic factors, since \(F\) is a finite
\(p\)-group. At each step a lift of a cyclic generator normalizes the
centralizer of the preceding term. Starting with \(S\)
we deduce that \(C_S(F)\) is infinite. Adjoining an element of this
centralizer outside \(F\) gives a direct product with \(C_p\).
Repeating the argument with the enlarged finite subgroup proves the claim.

There is an elementary extension to composite exponents. Let \(d\) be
any positive multiple of a prime \(p>P\), and let \(k\ge n\). The group defined
as \(B(k,p)\) with \(d\) in place of \(p\) has infinitely many conjugacy
classes of elements of order \(d\). Indeed we map the generators to
\((z_1,t),(z_2,1)\) in \(G_\infty\times C_d\), where \(t\) generates
\(C_d\). The image of the derived subgroup is \(G_\infty\times 1\)
by perfectness, so the map is onto. For mutually nonconjugate \(g\)
in \(G_\infty\), any lifts of \((g,t)\) have order \(d\) and remain
mutually nonconjugate.

\subsection{Two torsion-free examples}

\begin{proof}[Proof of Corollary~\ref{cor:torsionfree}]
Let \(k\ge n\) be fixed. For both examples we form a reduced product
over the primes \(p>P\). For the first we use \(G(p)=B(k,p)\) with
its two specified generators. We denote by \(H\)
the subgroup generated by the two sequences of corresponding generators
in the reduced product
\[
 \left(\prod_{p>P}G(p)\right)\bigg/
 \left(\bigoplus_{p>P}G(p)\right),
\]
where the denominator consists of the sequences of finite support.
The subgroup \(H\) is \(k\)-Engel since every coordinate satisfies the law. It is
torsion-free since a sequence whose \(r\)-th power is trivial off a
finite set, for \(r>0\), is trivial off that set together with the
finitely many prime divisors of \(r\).

Suppose \(H\) is nilpotent of class \(\le d\), with \(d \ge 1\). Every left-normed commutator
of length \(d+1\) in its two generators is trivial. There are only finitely many such words,
so off a single finite set all of them vanish in the two generators of \(G(p)\). This forces
\(G(p)\) to have class \(\le d\) there. Indeed, the commutators of length
\(d\) in the given generators commute with each generator and hence are
central. Passing to the quotient by the center gives the assertion by
induction on \(d\), starting with \(d = 1\). This contradicts the
infinitude and finite exponent of each finitely generated \(G(p)\).
Hence \(H\) is a
two-generator counterexample. Its abelianization is \(\Z^2\).
Indeed any relation holds for all but finitely many primes, so both
exponent sums vanish modulo all those primes by the maps
\(B(k,p)\to C_p^2\). Hence both sums are zero.

For the perfect example we use \(G(p)=G_\infty\) from the construction
for \(p\), with the images of the same generators. The resulting
subgroup is again torsion-free and \(k\)-Engel.
It is nontrivial since the first generator is nontrivial in every
coordinate. Both words of Section~\ref{sec:perfect} vanish on this
marked pair in every coordinate. Their exponent sums kill both
generators in the abelianization of the subgroup itself. Thus it is
perfect and cannot be nilpotent. Being finitely generated, it is
not locally nilpotent. In fact it has no nontrivial finite quotient,
since every finite \(k\)-Engel group is nilpotent by Wilson's theorem.
\end{proof}

\subsection{Finitely presented covers}

Let \(k\ge n\) and let \(p>P\) be prime. If a finitely presented
group \(M\) maps onto \(B(k,p)\), its finite residual, \(G_\infty\)
or either group of Section~11.2, then \(M\) maps onto a non-elementary
hyperbolic group. This also applies to covers of the relatively free
\(k\)-Engel group of any finite rank at least two, since that group
maps onto \(B(k,p)\). We use the marked-group argument of Benli,
Grigorchuk and de la Harpe \cite[Proposition~3.3]{bgh}.

First suppose \(M\) maps onto \(G_\infty\).
We write the images of its generators as words in \(z_1,z_2\), and
express \(z_1,z_2\) as words in those images. After substitution,
the defining relators of \(M\) and the two equalities recovering
\(z_1,z_2\) hold together at some finite stage. Thus \(M\) maps
\emph{onto} that stage.

For either reduced-product subgroup the same finite list of equalities
holds in all but finitely many coordinates. Thus in both cases \(M\)
maps onto all sufficiently late stages for all but finitely many primes.
The starting stage may depend on the prime. This uses no projection
from the reduced product to a fixed coordinate.

Consequently \(M\) contains a free group of rank two. Indeed, at the
finite stage we consider a loxodromic element and its conjugate by an
element outside its maximal elementary subgroup. The two endpoint pairs are
disjoint by Section~2.1. At a fixed base point the Gromov products
between powers of the two different elements are bounded, since the
two orbits have disjoint limit sets. Sufficiently large powers freely
generate by the broken path lemma of Section~5.1 applied to successive
syllables of a reduced word. Lifts to \(M\) still freely generate.
In particular none of the indicated \(k\)-Engel groups is finitely
presented. This argument gives no such conclusion for the simple
quotient of Section~11.1.

In fact, let \(K\) be the kernel of the given map from \(M\) onto
one of the groups listed at the start of this subsection. For every
countable group \(C\) there exists \(L\triangleleft M\) with \(L\le K\) such that \(C\)
embeds in \(K/L\). To see this, write \(\varphi:M\to G_i\) for the
surjection just obtained. In the rank-two free subgroup of \(G_i\)
the intersection with \(\varphi(K)\) is normal and nontrivial,
since \(G_i/\varphi(K)\) satisfies the Engel law. This intersection
cannot be cyclic, as the axis of a normal infinite cyclic subgroup
would be invariant under the whole free group in its Cayley tree.
Thus \(\varphi(K)\) is non-elementary. By Ol'shanskii
\cite[Theorem~3]{sq} it contains a free subgroup \(F\) of countably
infinite rank such that every normal subgroup of \(F\) is
\(F\cap N\) for some \(N\triangleleft G_i\). We may therefore choose
\(N\) so that \(F/(F\cap N)\cong C\). With \(L=K\cap\varphi^{-1}(N)\)
we can identify \(K/L\) with the image of \(\varphi(K)\) in \(G_i/N\),
which contains the required copy of \(C\).

\appendix
\section{Numerical bounds for the cone theorem}

\label{app:bounds}
Sections~3--11 require only the existence of the constants in the cone
theorem of Section~2.1. To specify an individual presentation we now
give explicit values. Throughout the appendix we use the numbering
of Coulon's text on small cancellation and the Burnside problem cited
in Section~2.1. We prove that one may take
\[
 D=10^8\qquad\text{for }0<\delta\le 10^{-1000},\quad
 \Delta\le 10^{-1000},\quad \rho\ge 10^{35}.
\]
Here \(\Delta\) denotes the supremum of the intersection diameters
in Theorem~\ref{thm:cone}. The choice of the remaining parameters when
one uses only existence of the cone constants is given in Section~2.3.

The proof of Proposition~6.4 in \cite[p.~47 of the author's text]{c14}
asks for \((1+1/\sinh\rho_0)/24\le 1/50\), although the left side exceeds
\(1/24\) for every \(\rho_0>0\). We avoid this choice and replace the use
of Proposition~5.27 there by a direct comparison of the six distances
among four points. Proposition~4.4 gives the cubic error bound \(w^3/12\)
used below when \(\sinh\rho\ge1\). We then pass from the local estimate
to the whole cone space by Theorem~A.1 and apply Theorem~3.2 to the
rotation family.

For the qualitative assertion, Proposition~5.27 permits any fixed
positive cubic error coefficient. Thus by Proposition~4.4(i) we may
use \(1/12\) throughout the proof of Proposition~6.4 in place of \(1/50\).
We first choose the comparison scale \(t\) sufficiently large using
\(2\operatorname{arsinh}(t/\pi)\), then increase the radius threshold
until \(t<\pi\sinh\rho_0\). Proposition~4.4(ii) now gives the required
uniform lower bound.

\subsection{Four points and six chains}

Let \(\delta \le 10^{-1000}\) be the hyperbolicity bound on the base
\(Z\). We assume the overlap bound of Section~2.1, denoted by
\(\Delta\), so \(\Delta \le 10^{-1000}\). We fix
\[
 R_{\ast} = 10^{15},\qquad a_{\ast} = 10^{-30},\qquad N_{\ast} = 10^{60}.
\]
We will prove that each \(R_\ast\)-ball of the space \(\dot Z\) before dividing by \(J\) is
\(10\)-hyperbolic.

First, any single cone with its own metric is \(6\)-hyperbolic. Write \(r,s\) for radii,
\(\theta\) for the angle at the apex \(v\) (base distance divided by \(\sinh \rho\) and capped
at \(\pi\)), and \(d\) for the cone distance. Put
\[
 F = \max (\exp (-\min (r,s)), \sin (\theta /2)).
\]
Then \(F/3 \le \exp ((d-r-s)/2) \le 2F\). Indeed
\[
 \cosh d = \cosh (r-s) + 2 \sinh r \sinh s \sin^2(\theta /2).
\]
The upper bound follows from \(\exp (d) \le 2 \cosh d\). For the lower
bound we use \(d \ge |r-s|\) and, when \(\min (r,s) \ge 1\),
\(\exp (d) \ge \cosh d \ge \exp (r+s) \sin^2(\theta /2)/4\).
If \(\min (r,s) < 1\) the lower bound \(d \ge |r-s|\) suffices.

For any triple of points the \(F\) on one side is at most twice the larger \(F\) on the other
sides, by subadditivity of the capped sine of half the angle as a function of base distance. A
point equal to \(v\) may use any base direction. Taking logarithms gives the product
inequality at \(v\) with constant \(\log 12 < 3\). Lemma~2.1 gives the bound at every
basepoint. We also use that at fixed radii the distance is nondecreasing and \(1\)-Lipschitz
as a function of base distance. In the plane comparison triangle an angle change can be made
on the circle of smaller radius at cost at most \(\sinh \rho\) times the angle change.

Let four points in the ball be given. For each of the six pairs
there is a chain in the attached space of cost at most the distance
plus \(1/100\). By the chain definition and Lemma~5.6 we may assume
that each step is measured in the base or in a specified cone and that
all intermediate points lie in the base. Each chain costs \(\le 3R_{\ast}\).
For a point off the base we record its radius and a base direction,
even at an apex.

We first shorten the description of each chain by combining consecutive
steps between base points of cost \(\le a_{\ast}\) per step. Each such
step of cost \(u\) spans an ambient base distance \(w \le u+u^3\).
For a cone step this follows from
\(\mu (w)\), the cone distance at radius \(\rho\) for base separation \(w\), and the lower
comparison of Proposition~4.4 and Lemma~5.8. First \(w \le \pi \sinh (u/2) \le 2u\) and then
\(w-w^3/12 \le \mu (w) \le u\). Replacing each such run by a single
base step thus increases the cost of a chain by at most
\(3R_{\ast} (a_{\ast})^2\) in total.

Each chain has at most \(3R_{\ast}/a_{\ast}\) longer steps and at most
two steps involving off-base ends. The number of runs is at most one
more than the number of uncompressed steps. Hence the total number of
remaining steps, recorded base points (including the four directions
or base points of the original quadruple) and cones used is less than
\(N_{\ast}\). We retain only cones used by these steps or containing
one of the original points off the base. In each we mark the base
points used by its steps, including the directions of off-base ends.
We assign each off-base point the same direction throughout. In
particular, for a chain consisting of one cone step both directions
are available.

\subsection{Approximating the base by a finite tree}

We approximate the recorded base points by a finite metric tree \(T\).
Let \(z_i\) be these points, with one of them, \(o\), as root. For
each pair \(i,j\) we replace \((z_i\mid z_j)_o\) by the maximum, over
simple chains of indices from \(i\) to \(j\), of the minimum of the
successive products. The diagonal value remains \(d(o,z_i)\). These
new products are at least the original ones and exceed them by at most
\(N_{\ast}
\delta\) by successive product inequalities. The first and
last steps bound the new product above by the shorter of the two
interval lengths. Concatenation gives the product inequality with
zero error. Thus identifying the intervals \([0,d(o,z_i)]\) in pairs
up to the new products gives a metric tree. Distances between the
terminal points in \(T\) are at most their original distances.

Any point of \(T\) can be represented in \(Z\) by using any one of its intervals and the point
at the same parameter on \([o,z_i]\). For \emph{any} two such choices, their base distance
differs from the tree distance by \(\le e_{\ast} = 10^{-900}\). In fact at parameters \(u,w\)
on the intervals for \(i,j\) the product in \(Z\) is within \(2\delta\) of \(\min
(u,w,(z_i\mid z_j)_o)\). This follows by applying the product inequality
twice along the segments in both directions and using the upper bound
\(\min (u,w)\) on the product. The resulting distance error is
\(\le 2N_{\ast} \delta +4\delta\).

In \(T\) let \(T_i\) be the subtree spanned by the marked base data of the \(i\)-th retained
cone. Every representative of every point of \(T_i\) has distance \(\le 4e_{\ast}\) to \(Y_i\)
in \(Z\). Indeed, the tree point lies between two marked points, so
the product of the corresponding base points at the representative is
at most \(3e_{\ast}/2\). The claim follows by \(2\delta\)-quasiconvexity.
For a singleton the same conclusion holds. Consequently distinct
\(T_i,T_j\) have intersection of diameter \(\le 20e_{\ast}\). Indeed Lemma~2.13 gives
\[
 \diam (N_{4e_{\ast}}(Y_i) \cap N_{4e_{\ast}}(Y_j)) \le \Delta + 8e_{\ast} + 4\delta,
\]
and the comparison with \(T\) adds at most \(e_{\ast}\).

Collapsing each component of the union of the pairwise intersections
gives a metric tree \(T'\). The length lost on any arc is at most \(20(N_{\ast})^2 e_{\ast}\), since each
intersection is a subtree. In \(T'\) the resulting subtrees \(T_i'\) share at most single
points. One can see this by subdividing the finite tree at every endpoint of the subtrees and
every branch vertex. Each uncollapsed open edge has a unique preimage edge.

We replace each \(T_i'\) by the radius \(\rho\) cone on \(T_i'\), attaching the complementary
parts of the tree at the corresponding base points. A singleton subtree contributes a radial
segment. This defines a finite tree of metric spaces glued at points. Indeed, in the
subdivided tree each connected set of edges belonging to one \(T_i'\) can be replaced by a
star with one leaf for each of its vertices, keeping all attachments there. The resulting
incidence graph is a tree.

Thus distances are sums of component distances along the unique route, and each component
embeds isometrically. The resulting space is \(6\)-hyperbolic. In gluing two spaces at a
point, the four-point bound with the same constant follows by using the gluing point for a
single observation on the far side. In a two-against-two split the two cross sums coincide and
dominate the third sum. The assertion follows by induction on the number of pieces.

\subsection{Comparing all six distances}

We map the four points to this model, retaining their specified radii
and using the images of their directions off the base. A base step
never lengthens, since an arc of \(T'\) costs at
most its tree length even through any cone. A cone step never lengthens either, since the
distance of its marked directions in \(T_i'\) is at most their original ambient distance and
therefore at most their intrinsic distance in \(Y_i\). The model distance is thus at most the
original distance plus \(1/10\).

For the converse bound we follow the unique route in the model.
Each cone occurs at most once, so the portions in the remaining tree
form at most \(N_{\ast}+1\) arcs between successive cone passages or
the ends. We represent a base point of \(T'\) by a preimage in \(T\)
and any of its representatives in \(Z\). For a cone passage we take
the preimage in \(T_i\) and move its representative by \(\le 5e_{\ast}\)
into \(Y_i\). For the four original points we use their exact off-base
directions or actual base points. At a junction on the base we may
use a separate adjusted representative for an incident cone. For any
two base representatives thus chosen, the difference between their distance in \(T'\) and
their distance in \(Z\) is bounded by
\[
 20(N_{\ast})^2 e_{\ast} + 11e_{\ast} < 10^{-750}.
\]
This includes two choices at a common junction. For the two directions of a cone passage the
intrinsic distance in \(Y_i\) adds at most \(8\delta\) to the upper bound.
The \(1\)-Lipschitz dependence proved above gives the same allowance
for the corresponding step in the actual cone, even for a passage
starting or ending off the base. A base step joins any two different
representatives of a junction. The total extra cost of the route in
\(\dot Z\) is less than \(1/10\). Consequently all six distances are within \(1/10\) of their
values in the \(6\)-hyperbolic model. This proves the asserted \(10\)-hyperbolicity on each
ball.

\subsection{From local bounds to the quotient}

The cone space is a length space by Proposition~5.10. It is \(50\delta\)-simply connected in
the sense of Lemma~6.2 (loops are normally generated up to free homotopy by loops of diameter
less than \(50\delta\)). Thus Theorem~A.1 of \cite{c14} applies with local radius \(10^{15}\)
and local hyperbolicity constant \(10\), since \(10^{15} > 10^7 \cdot 10\) and \(50\delta <
10^{-5} \cdot 10^{15}\). We can take \(\delta_1 = 10^5\) as a global hyperbolicity bound for
\(\dot Z\).

Lemma~6.5 gives a rotation family with separation \(\sigma = 2\rho\).
It remains to make the threshold in the proof of Theorem~3.2 explicit.
Coulon requires \(\sigma_0 \ge 10^{20} \delta_1\) and two stability
properties. We verify both for \(\sigma_0 = 10^{30} \delta_1\).

\begin{enumerate}
\item For \(0 \le h \le \delta_1\) a \((1,h)\)-quasigeodesic locally on length \(\sigma_0/25\)
is globally a \((2,h)\)-quasigeodesic. Here the convention is that the distance along the
parameter is at most twice the metric distance plus \(h\), and bounds the metric distance
above. We subdivide any longer subinterval into equal parts of lengths in
\([100\delta_1,200\delta_1]\). Adjacent products are at most \(h/2\) by the local estimate and
the loss on each step is at most \(h\). The distance estimate of Section~5.1, which uses only
products, gives at least half the parameter length.

\item In a sequence \(z_0,\ldots,z_k\) with adjacent products \(\le 7\delta_1\) and internal
steps \(\ge \sigma_0\) (the first and last steps may be short), one has \((z_0\mid z_k)\) at
each vertex \(\le 12\delta_1\). The two inductions of Section~5.1 give \(\le 9\delta_1\) since
they only need long steps between internal vertices. For every \(x\) some \((z_i\mid
z_{i+1})_x\) is at most \((z_0\mid z_k)_x + 22\delta_1\), as required
there. Indeed, let \(b =
(z_0\mid z_k)_x\). If \(d(x,z_0) \le b+\delta_1\)
the first step suffices. Otherwise let \(i\) be the first index with
\((z_0\mid z_{i+1})_x \le b+\delta_1\). Then \((z_i\mid z_k)_x \le
b+\delta_1\) by the product inequality. Also
\[
 (z_i\mid z_k)_x + (z_0\mid z_{i+1})_x \ge b + (z_i\mid z_{i+1})_x - 9\delta_1,
\]
by the vertex bound at \(z_i\) and the triangle inequality through \(z_i\). This proves the second condition.
\end{enumerate}

Since \(2\rho>\sigma_0\), the quotient metric makes \(\dot Z/J\) a
length space by Proposition~3.14 of \cite{c14}. The paragraph immediately
preceding that proposition gives the covering off the apices.
Corollaries~3.12--3.13 and Proposition~3.15 now give exactly the
displacement, stabilizer and ball assertions, using \(\sigma /10 = \rho /5\) and \(\sigma /40
= \rho /20\). For the closed-ball assertion at \(t\ge 2r>0\), each
nontrivial element of \(J\) moves the center by at least \(4r\).
Translating one of two points of the ball thus cannot shorten their
distance. Lifts of any point of the quotient ball approaching the
infimal distance from the center eventually coincide, since two distinct
lifts within \(r+o(1)\) would give a nontrivial center displacement
\(\le 2r+o(1)\). This also gives surjectivity on the boundary.
Proposition~3.18 of \cite{c14} gives hyperbolicity constant \(600\delta_1 < D\)
on the quotient. The properness, cocompactness and geodesicity arguments of
Propositions~6.9--6.10 apply with this constant, which is smaller than \(\rho /100\). In fact
they need only finite stabilizers at the apices, the ball assertion off the apices, finitely
many orbits of pieces, cocompactness on the base and on each piece, and the lower distance
comparison of Lemma~5.8. This establishes the constants in Theorem~\ref{thm:cone}.
\hfill\(\square\)

\phantomsection
\addcontentsline{toc}{subsection}{Scope of the companion verification script}
\subsection*{Scope of the companion verification script}

The standard-library program \texttt{verify.py} checks the free-word
identities through Engel index \(14\), the four position classes and their
transitions through \(524\,287\) letters, and the height recurrence through
\(10\,000\) levels. Its finite tests include the port maps, prefix domains,
cyclic coefficients, and \(361\,332\,736\) comparisons of patterns and offsets
at depth nine in three free products. It checks the Heisenberg elimination
by polynomial identities over the integers, tests tree configurations,
and verifies \(26\) affine implications of the projection estimates by
exact elimination. It tests the two initial relations and their cyclic
overlaps for \(1\le b\le16\). It also checks \(44\) scale inequalities, selected
bounds in Appendix~A, and the final comparisons of binary exponents.
The geometric premises of the affine implications are inputs. The
proofs for arbitrary groups and actions, the quotient induction and
the direct-limit argument are established mathematically in the paper.

\clearpage
\phantomsection
\addcontentsline{toc}{subsection}{Formalization}
\subsection*{Formalization}

The accompanying Lean~4 archive \texttt{engel-groups-prime-exponent-lean4.tar.gz}
formalizes all numbered theorems, propositions, lemmas and corollaries
in this paper (including Theorem~1.1, Corollary~1.2, Theorem~2.1,
the cone-quotient and tower constructions, the reversal bounds, and
Corollary~11.2), without assuming Wilson's theorem as an external
axiom. Additional unnumbered consequences from Section~11.3 formalized
alongside them are documented in the archive's \texttt{SCOPE.md} and
\texttt{verification.json}, which record the Lean entry points,
hypotheses and types for each formalized result. Every numbered
theorem, proposition, lemma and corollary statement is verbatim
identical to release~\texttt{v1.0.3}.

\phantomsection
\addcontentsline{toc}{subsection}{Author contributions and AI disclosure}
\subsection*{Author contributions and AI disclosure}
{\hyphenpenalty=10000
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.\par}

\phantomsection

\end{document}